\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,upref,booktabs,array}
\usepackage{mathtools,microtype,tikz-cd}
\usetikzlibrary{arrows.meta,positioning}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The maximal rank of a 4 × 4 × 4 tensor is eight},
  pdfsubject={Tensor rank over algebraically closed fields of characteristic zero},
  pdfkeywords={tensor rank, matrix pencils, cyclic algebras, Pfaffians}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\numberwithin{equation}{section}
\DeclareMathOperator{\MaxR}{MaxR}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Pf}{Pf}
\DeclareMathOperator{\Ann}{Ann}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\disc}{disc}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\Sym}{Sym}
\newcommand{\kk}{\mathbb K}
\newcommand{\PP}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\Rk}{\mathrm R}
\newcommand{\spn}[1]{\langle #1\rangle}
\newcommand{\pair}[2]{\langle #1,#2\rangle}
\newcommand{\mat}[1]{\begin{pmatrix}#1\end{pmatrix}}
\newcommand{\smat}[1]{\left(\begin{smallmatrix}#1\end{smallmatrix}\right)}
\newcommand{\J}{\mathcal J}
\newcommand{\TT}{\mathcal T}

\newcommand{\eps}{\varepsilon}
\title{The maximal rank of a \(4\times4\times4\) tensor is eight}
\author{Kristoffer Josefsson\thanks{Lean~4 formalization: \url{https://github.com/kejace/maxrank-444}.}}
\date{13 December 2026}
\begin{document}
\maketitle
\begin{abstract}
The maximal rank of a \(4\times4\times4\) tensor over an algebraically
closed field of characteristic zero is eight, one more than the generic
rank. Exterior multiplication on two generators attains the bound.
For the upper bound we show that every four-dimensional matrix space
lies in the span of eight rank-one matrices. The main construction
uses a rank-one perturbation of a cyclic slice to obtain five terms.
A binary Pfaffian selects a plane on which a residual pencil can be
reduced to three terms. When the plane contains no cyclic vector, the
determinant surface supplies a different decomposition.
Over $\mathbb R$, we also prove that every four-slice family of realified
$2\times2$ complex matrices, and every real four-dimensional matrix space
in $M_4(\mathbb R)$ containing an invertible slice and preserving a real
plane, has real tensor rank at most eight.
\end{abstract}

\section{Introduction}

The rank of a tensor is the least number of simple tensors summing to it.
Write $\MaxR_{\kk}(m,n,p)$ for the largest rank in
$\kk^m\otimes\kk^n\otimes\kk^p$.

\begin{theorem}\label{thm:main}
For every algebraically closed field $\kk$ of characteristic zero,
\[
                      \MaxR_{\kk}(4,4,4)=8 .
\]
In particular the complex maximum exceeds the generic rank by one.
\end{theorem}

The generic rank is $\lceil64/10\rceil=7$ by Lickteig's formula
\cite{Lick}. The classical estimates \cite{AS,AL,SMS} give an upper
bound of ten, using the even-slice bound of Atkinson and Lloyd
\cite{AL}. An unpublished manuscript \cite{OMR} proposes the interval
$[8,9]$ over $\mathbb C$. We use its exterior-algebra example and
substitution argument, giving the details below. Our upper bound is
independent of that manuscript.

The exterior algebra on two generators is local of dimension $n=4$.
Its multiplication has rank one above the lower bound $2n-1$ for
local algebras \cite{Blaser}. For comparison, Yang \cite{Yang} reports
a maximum of nine over $\mathbb F_2$ in the same format. In large
complex cubic formats, Buczyński and Michałek \cite{BM} give the
bound $n^2/3+O(n^{3/2})$.

\paragraph{Formal verification.}
The equality $\MaxR_{\mathbb C}(4,4,4)=8$ and the real-rank theorems of
Section~\ref{sec:real} have been verified in Lean~4.36 and cross-checked
independently with two external kernel verifiers. The proofs use only
propositional extensionality, classical choice and quotient soundness, contain
no unproved placeholders, and rely on no trusted external evaluation; the
complete Lean~4 formalization is available at
\mbox{\url{https://github.com/kejace/maxrank-444}}.

\paragraph{Field transfer (paper proof).}
The lower bound works over any field. For the upper bound, embed the
field generated over $\mathbb Q$ by the tensor entries into $\mathbb C$
by sending a transcendence basis to algebraically independent numbers.
The equations for eight summands then have a complex solution. By the
weak Nullstellensatz they have one over the algebraic closure of the
coefficient field, hence over $\kk$.

\paragraph{Why five terms and three?}
After the reductions of Sections~\ref{sec:pre} and~\ref{sec:der},
the slice space contains $I$ and a cyclic matrix $M$. Make $M$
self-adjoint for a suitable symmetric form. Subtracting a general
self-adjoint rank-one matrix gives simple spectrum, so four diagonal
units and the subtracted matrix account for $I,M$. Can we use these
five matrices to give the remaining slices common left and right null
lines? If the resulting three-by-three pencil has simple spectrum,
three more terms suffice.

Section~\ref{sec:absorb} constructs the null lines by lifting from a
kernel plane selected by a binary Pfaffian. We treat degenerate
Pfaffians in Section~\ref{sec:pf}, repeated eigenvalues of the residual
pencil in Section~\ref{sec:cubic}, and planes without cyclic vectors in
Sections~\ref{sec:noncyclic}--\ref{sec:quadric}. Section~\ref{sec:assembly}
combines the choices, and Section~\ref{sec:real} records our kernel-checked
real-rank theorems for realified $M_2(\mathbb C)$ slice spaces and real
invariant-plane spaces. Throughout, general means on a nonempty Zariski
open set. All pairings are bilinear.

\section{Slices, pencils and a sharp example}\label{sec:pre}

\begin{definition}[Rank of a slice space]
For a matrix space $W$, let $\Rk(W)$ be the least number of rank-one
matrices whose span contains $W$.
\end{definition}
If the slices $T_k$ span $W$, then $\Rk(T)=\Rk(W)$, since
\[
 T_k=\sum_{j=1}^r w_{kj}u_jv_j^T\ \text{for all }k
 \quad\Longleftrightarrow\quad
 T=\sum_{j=1}^r u_j\otimes v_j\otimes w_j .
\]
A slice is any contraction in one mode; the mode is deficient if its
contraction map has nonzero kernel. We freely change bases and permute
modes, and write $E_{ij}=e_i e_j^T$.

\begin{lemma}[Diagonalizing a pencil]\label{lem:pencil}
An $n\times n$ pencil $\spn{G,B}$ with $G$ invertible and $G^{-1}B$
diagonalizable costs $n$ terms. In particular this holds if the binary
determinant has $n$ distinct projective zeros, after choosing $G$.

If a space $W\subset M_4(\kk)$ of dimension at most four contains
such a two-dimensional pencil, then $\Rk(W)\le8$. Two rank-two
members spanning a pencil with an invertible member suffice.
\end{lemma}
\begin{proof}
Write $G^{-1}B=S\diag(\lambda_j)S^{-1}$. The same terms work for
every member:
\begin{equation}\label{eq:pencil}
 sG+tB=\sum_{j=1}^n(s+t\lambda_j)(GSe_j)(e_j^TS^{-1}).
\end{equation}
Distinct determinant zeros give distinct eigenvalues of $G^{-1}B$.

For $n=4$ make $G,B$ diagonal and complete the slices by $C,D$,
padding with zeros. The four diagonal units let us replace the
remaining pencil by
\[
 sC+tD-h\diag(s+t,2s+t,3s+t,4s+t).
\]
The leading determinant coefficient in $h$ has four simple zeros,
so the discriminant is nonzero for general $h$. Apply \eqref{eq:pencil}
again.

If $G=sB_1+tB_2$ is invertible with both $B_i$ of rank two,
$sG^{-1}B_1$ and $tG^{-1}B_2$ are complementary projections:
their images span four-space and they sum to $I$.
\end{proof}

\begin{proposition}[Three slices]\label{prop:seven}
$\MaxR_{\kk}(4,4,3)\le7$. Thus a deficient mode gives at most seven
terms and a rank-one slice in any mode gives at most eight.
\end{proposition}
\begin{proof}
A regular pencil of size $n\le4$ needs at most $n+1$ terms except
possibly when its quotient is $J_2(\lambda)\oplus J_2(\lambda)$,
which needs at most six. Here Jordan blocks have ones above the
diagonal. Indeed one largest block for each distinct eigenvalue
gives a cyclic direct sum by the Chinese remainder theorem. Changing
the last column in a companion basis prescribes any simple spectrum
at the cost of one term. The remaining blocks have size one except
in the indicated case, where we change the two blocks separately.

A singular four-by-four pencil $P=sB+tC$ needs at most five terms.
If its maximum matrix rank is at most two, decompose $B,C$ separately.
Otherwise take $B$ of rank three. In the presence of a common left
or right kernel vector, transpose if necessary and delete a zero row.
Reduce $B$ to $[I_3\ 0]$. The first three columns need four terms
and the last column one. In the remaining case write
$\adj P=hvw^T$ with $v,w$ homogeneous polynomial vectors, each with
coprime entries. Indeed the adjugate has rank one over $\kk(s,t)$.
Divide a nonzero column by its content. Primitivity forces all other
columns to be polynomial multiples of this vector, and we extract
the content of the row of multipliers. Both vector degrees are positive
since they give kernel vectors. Their sum with $\deg h$ is three.
General contractions of $v,w$ have simple zeros disjoint from each
other and from the zeros of $h$. To see this, both systems are free
of base points and have degree one or two. Two independent squares
of linear forms have a sum with distinct zeros. Avoiding any given
finite set excludes only finitely many hyperplanes. Hence for suitable
$u,r$ and a further linear form $\ell$,
\[
                 \det(P+\ell ur^T)=\ell h(r^Tv)(w^Tu)
\]
has four simple zeros. The new pencil and the correction use five terms.

Now consider three independent slices. If one, $A$, has rank at most
two, the preceding bounds suffice except when it has rank two and
the remaining pencil is exceptional. Normalize the latter to $I,C$
with $C^2=0$ and $\rk C=2$. If any $C+tA$ is outside the exception,
use the regular pair $I,C+tA$ together with $A$. Otherwise the
$t^2$ coefficient in
$(C+tA-\tr(C+tA)I/4)^2=0$ gives a square-zero matrix after subtracting
the scalar part of $A$. This scalar is zero since $A$ is singular.
Thus $A^2=0$, $\im A=\ker A$ and $\im C=\ker C$. If these planes
coincide, $A,C$ induce isomorphisms from the same quotient to that
plane. Some $C+tA$ has rank one by the binary determinant and
independence. Its type $J_2(0)\oplus 0\oplus 0$ contradicts exceptionality.
Otherwise write $A=R_1+R_2$ using an image basis whose first vector
is outside $\ker C$. Both terms kill $\im A$. If $CR_1+R_1C=0$,
the image line of $R_1$ is invariant under $C$, hence killed by it.
Thus $C+R_1$ is traceless with nonzero square and is outside the
exception. Use $I,C+R_1$ and the two terms $R_i$.

If every nonzero slice has rank at least three, choose a singular
one by homogeneity and put it in the form $A=\diag(I_3,0)$. Write
the remaining pencil as $\smat{D&p\\q&d}$ in sizes $3,1$.
When $d\ne0$ as a form, add $h\ell_i$ to the first three diagonal
entries. The leading determinant coefficient is $\ell_1\ell_2\ell_3d$,
which we can make square-free. This uses the three units already
allocated to $A$ and four terms for the modified pencil. When $d=0$
and $p$ or $q$ is identically zero, fill the missing column or row
to make $d\ne0$, then project it away. Otherwise choose a third basis
vector $v$ and dual row $w$ on the first three coordinates so $qv,wp$
are independent. Independence and $wv\ne0$ are open conditions,
after which one rescales. Independence is possible unless all entries
of $p,q$ are multiples of one form. In that case a nonzero pencil
member is supported on the leading three-by-three block, and subtracting
an eigenvalue times $A$ gives rank at most two. In the independent
case change only the first two diagonal entries. The leading coefficient
is $-\ell_1\ell_2(qv)(wp)$, again giving seven terms.
Dependent slices reduce to a pencil. The last assertions follow by
changing modes and, for a rank-one slice, subtracting that slice.
\end{proof}

\begin{corollary}\label{cor:line}
If $I\in W$ and $W$ has a common right or left eigenvector, then
$\Rk(W)\le8$ in format $4\times4\times4$.
\end{corollary}
\begin{proof}
Contracting with the vector gives a rank-one slice in the column or
row mode, since $I$ ensures that the contraction is nonzero.
\end{proof}

\begin{proposition}[An identically singular mode]\label{prop:sing}
If the determinant vanishes identically on a slice space in any mode,
then $\Rk(T)\le8$.
\end{proposition}
\begin{proof}
By Proposition~\ref{prop:seven} and separate decompositions we need
only treat a four-space of maximum matrix rank three. Normalize a
rank-three slice so the general matrix is
\[
 \mat{tI_3+M(x)&u(x)\\ v(x)^T&0},\qquad x\in\kk^3 .
\]
The bottom right entry vanishes by the cubic coefficient in $t$.
Expanding $v^T\adj(tI_3+M)u$ gives $v^TM^j u=0$ for $j=0,1,2$.
The maps $u,v$ have rank at least two or the last column or row
suffices. At least one has rank two since the product of the transpose
of the coefficient matrix of $v$ with that of $u$ is skew of odd size.
Over $\kk(x)$, either $Mu$ is proportional to $u$ or $u,Mu$ span
$\ker v^T$, which is then $M$-invariant. After transposition if needed,
$v^TM=\ell v^T$. Coprimality of the entries of $v$ makes $\ell$ a
linear form or zero. Absorb it into $t$ to arrange $v^TM=0$.

If $v$ has rank two, normalize $v=(-y,x,0)^T$ with new variables
$x,y,z$. Then $u=(ax,ay,u_3)^T$ with $a\ne0$, and the top two rows
of $M$ are $(x,y)^T h$ for a constant row $h$. Subtract $h_j/a$
times the last column from column $j$ for $1\le j\le3$. The third
column is supported only in row three, so Proposition~\ref{prop:seven}
applies.

If $v$ has rank three, first normalize $u=(x,y,0)^T$. Orthogonality
and a scaling of the last row give $v^T=(-y,x,z)$, taking its last
entry as $z$. Write $p=(x,y)^T$ and $r=(-y,x)$. Then
\[
              M=\mat{p h+z C\\-r C}
\]
for a constant row $h$ and a two-by-three matrix $C$. Indeed at
$z=0$ the top two rows of $M$ are multiples of $p$ column by column.
Subtract these, divide by $z$ and use $v^TM=0$.
Subtract $h$ times the last column and write $C=[B\mid c]$.
Subtract $c$ times the bottom row from the first two rows. With
$t'=t-rc$ the extra top left term is
$(rc)I_2-cr=p(c_2,-c_1)$, removable by the last column.
Renaming $t'$ gives
\begin{equation}\label{eq:sing}
                    \mat{tI_2+zB&0&p\\-rB&t&0\\r&z&0}.
\end{equation}
Conjugating on the first two coordinates by $G\in\SL_2$ and replacing
$p$ by $G^{-1}p$ conjugates $B$ by $G$, since $G$ preserves the
alternating form. Rescale a conjugating matrix to take Jordan form.
For diagonal $B$ the diagonal positions and $(4,3)$ account for
$t,z$ with four terms. Each of $x,y$ needs one last-column term
and one column supported on rows three and four.
For $B=J_2(\lambda)$ subtract $\lambda$ times the $t$ slice from
the $z$ slice and add $\lambda$ times row four to row three. The
$x,y,z,t$ slices are now
\[
 E_{14}+E_{42},\quad E_{24}+E_{32}-E_{41},\quad E_{12}+E_{43},
 \quad E_{11}+E_{22}+E_{33}.
\]
Let $B_j$ collect their $j$th columns in that order. Then
$B_2=[e_4,e_3,e_1,e_2]$ and
$B_2^{-1}(B_3+B_4)=\smat{0&I_2\\I_2&0}$, a nonscalar involution.
Apply Lemma~\ref{lem:pencil} in this mode.
\end{proof}

\begin{proposition}[Exterior multiplication]\label{prop:witness}
Over any field the tensor
\[
 T^*=(I,N,P,D),\qquad N=E_{13}+E_{24},\quad P=E_{14},\quad
 D=E_{12}-E_{34}
\]
is equivalent to multiplication in the exterior algebra on two
generators and has rank eight.
\end{proposition}
\begin{proof}
In the basis $(yx,x,-y,1)$ these matrices are left multiplication
by $1,x,yx,y$, respectively. Here $x^2=y^2=xy+yx=0$.
For the upper bound the rows of the following table specify the
three factors of eight summands, with vectors written horizontally.
Their outer products sum to the indicated slices entry by entry
over $\mathbb Z$ \cite[Section 4]{OMR}.
\[
\begin{array}{ccc}
\toprule
u&v&w\\ \midrule
(0,1,-1,0)&(0,0,1,1)&(0,1,0,0)\\
(1,-1,1,0)&(0,0,1,0)&(1,1,0,0)\\
(-1,1,0,0)&(0,1,1,0)&(1,0,0,0)\\
(1,0,0,0)&(0,1,0,0)&(1,0,0,1)\\
(0,0,1,0)&(0,0,0,1)&(0,1,0,-1)\\
e_1&e_1&e_1\\
e_4&e_4&e_1\\
e_1&e_4&e_3\\ \bottomrule
\end{array}
\]
In any decomposition, two terms have independent pairs of coefficients
in $P,D$, by independence of these slices. Adding multiples of $P,D$
to $I,N$ eliminates both terms from the first two slices. The remaining
terms span a space containing $X=I+aP+bD$ and $Y=N+cP+dD$. Since
$DN=P$, $ND=-P$ and the other products of $N,P,D$ vanish,
\[
 X^{-1}=I-aP-bD,\quad Z=X^{-1}Y=N+(c-b)P+dD,\quad Z^2=0 .
\]
The minor on rows $1,2$ and columns $3,4$ is one in $Z$, so
$\rk Z=2$.

If $I,Z$ were in the span of five rank-one matrices (allow a zero
term), Cauchy--Binet applied to the factorization of $I$ selects four
with nonzero coefficients in $I$ and independent column and row
factors. Their contribution $G=I-\alpha uv^T$ is invertible, with
$uv^T$ the fifth term. Thus $D_0=G^{-1}(Z-\beta uv^T)$ is diagonalizable,
being conjugate to the diagonal of coefficient ratios. It follows that
$Z=D_0+uw^T$ with $w^T=\beta v^T-\alpha v^TD_0$.
Set $H=\ker Z=\im Z$ and $H_0=H\cap\ker w^T$. Then
$Z^{-1}H_0\cap\ker w^T$ has dimension at least $1+\dim H_0$ and
its intersection with $H$ is $H_0$. For a vector $y$ in the difference,
$0\ne D_0 y=Zy\in H_0\subset\ker D_0$, a contradiction. Hence at
least six terms remain after the two eliminations.
\end{proof}

\section{Spaces of derogatory matrices}\label{sec:der}

Henceforth we may suppose $W\subset\End(V)$ has dimension four,
$V=\kk^4$, and $I\in W$, by normalizing an invertible slice.
We may exclude rank-one slices in all modes and the pencils of
Lemma~\ref{lem:pencil}. In particular there is no nonscalar
diagonalizable member. We call these the standing exclusions.
Every occurrence of a common right or left eigenline below gives
the contraction of Corollary~\ref{cor:line}.

\begin{definition}
An endomorphism $M$ of a four-dimensional vector space $V$ is
\emph{cyclic} if some $v\in V$ makes $v,Mv,M^2v,M^3v$ a basis of $V$.
Otherwise $M$ is \emph{derogatory}.
\end{definition}
Equivalently, $M$ is cyclic if its minimal polynomial has degree four,
or if there is one Jordan block for each distinct eigenvalue.

\begin{lemma}\label{lem:linear}
If every member of $W$ is derogatory, there is a linear form $\theta$
on $W$ with $\theta(I)=1$ and $\rk(X-\theta(X)I)\le2$ throughout $W$.
\end{lemma}
\begin{proof}
Let $X$ be the generic matrix over the polynomial ring $S=\kk[W]$
with fraction field $L$. All maximal minors of the four vectorized
columns $I,X,X^2,X^3$ vanish identically, since they vanish on $W$.
Over $\overline L$ some eigenvalue has at least two Jordan blocks.
The set of such eigenvalues is Galois invariant by the three-row
minors of $X-\theta I$, and has size at most two.

If there are two, $X$ is annihilated by their separable monic quadratic
since the eigenspaces span. Its coefficients are fixed by Galois and
integral over $S$, hence in $S$ by characteristic zero and integral
closedness. The identity specializes at a nonscalar member with
discriminant nonzero, contradicting the exclusions. Thus the unique
such eigenvalue belongs to $S$ by the same reasoning. The factor
$z-\theta(X)$ of $\det(zI-X)$ is homogeneous since the product is
homogeneous (compare lowest and highest degrees). Hence $\theta$ is
linear. The three-row minors vanish in $S$ and therefore at every
point. At $I$ this forces $\theta(I)=1$.
\end{proof}

\begin{lemma}\label{lem:one}
In a linear space of matrices of rank at most one, either all images
lie in one line or all row spaces lie in one line.
\end{lemma}
\begin{proof}
Two nonzero outer products with both pairs of factors independent
have a sum of rank two. If two column factors are independent, their
row lines therefore agree. Every other nonzero column factor is
independent of at least one of them.
\end{proof}

\begin{theorem}[Three-dimensional spaces of bounded rank]\label{thm:compression}
Let $L\subset M_4(\kk)$ have dimension three and matrix ranks at most
two. Then its images lie in a fixed plane, its elements kill a fixed
plane, it maps a fixed hyperplane into a fixed line, or it is equivalent
by row and column operations to the alternating three-by-three matrices
padded with zeros.
\end{theorem}
\begin{proof}
Lemma~\ref{lem:one} covers maximum rank one. Put a rank-two member
$A$ in the form $I_2\oplus0$ and write another as
$B=\smat{D&P\\Q&H}$. The bordered minors of $tA+B$ are
\[
 h t^2+(h\tr D-\gamma\beta)t+h\det D-\gamma\adj(D)\beta
\]
for a column $\beta$ of $P$, a row $\gamma$ of $Q$ and the
corresponding entry $h$ of $H$. Thus $H=0$, $QP=0$ and
$Q\adj(D)P=0$. If $P$ or $Q$ vanishes throughout we are done.
Otherwise both have rank one generically by $QP=0$, hence rank at
most one everywhere.

If $P$ has a common image line, $Q$ kills it by density. Change the
first two coordinates by similarity to write $P=e_1w^T$, $Q=ve_2^T$.
Then $-D_{21}vw^T=0$ identically, whence $D_{21}=0$ by the integral
domain property. The hyperplane with second coordinate zero maps into
$\kk e_1$.

Otherwise $P=s(B)w^T$ with $w$ fixed and $s$ onto $\kk^2$. The row
line of $Q$ varies, being perpendicular to $s$ generically. Thus
$Q=v\tau(B)^T$ with $v$ fixed and $\tau$ proportional pointwise to
$Js$ for $J=\smat{0&-1\\1&0}$. The proportionality is constant.
Indeed adding an element of $\ker s$ to preimages of two independent
values shows that $\tau$ kills $\ker s$, and a linear endomorphism
preserving every line is scalar. Absorb the scalar and choose bases
on the last two coordinates to obtain a leading three-by-three block
$\smat{D&s\\-(Js)^T&0}$, zero elsewhere.

Use $s=(p,q)^T$ as coordinates on a complement of $A$ and arrange
$D_{11}=0$ there by subtracting multiples of $A$. The last minor
condition reads $p^2D_{21}-q^2D_{12}+pq(D_{22}-D_{11})=0$.
Comparing the four coefficients gives the general block
\[
 \mat{t&\mu p&p\\ \lambda q&t-\lambda p+\mu q&q\\ q&-p&0}.
\]
Subtract $\mu$ times column three from column two and $\lambda$ times
row three from row two. Taking rows in order $2,-1,-3$ (signs indicate
negation) gives all alternating matrices.
\end{proof}

\begin{proposition}[All members derogatory]\label{prop:der}
Under the standing exclusions, if every member is derogatory the tensor
is equivalent to $T_\star=(I,X_1,X_2,X_3)$, where
\[
 X_1=2E_{11}+E_{12}-E_{21},\qquad X_2=E_{13}+E_{41},\qquad
 X_3=E_{14}-E_{31}.
\]
In particular $\Rk(W)\le8$.
\end{proposition}
\begin{proof}
Apply Theorem~\ref{thm:compression} to $L=\ker\theta$ from
Lemma~\ref{lem:linear}. A common right or left null vector for $L$
is a common eigenvector for $W=\kk I\oplus L$. This eliminates
all but the hyperplane case, say $L(H)\subset\kk u$. If $u\in H$,
a row annihilating $H$ is a common left eigenvector. Otherwise choose
the decomposition $\kk u\oplus H$ by similarity. Members take the form
\[
                \mat{t+\ell^Tx&(Rx)^T\\Cx&tI_3}.
\]
A left null vector of $R$ or $C$ gives a common right or left
eigenvector, respectively. Reparametrize so $R=I_3$ and keep the
letters $C,\ell$ for the new invertible matrix and column.
At $t=0$ the characteristic polynomial is
$z^2(z^2-(\ell^Tx)z-x^TCx)$. Since a skew matrix of odd size is
singular, $x^TCx$ is not identically zero. If the quadratic discriminant
were nonzero generically, the two roots would be distinct and nonzero
generically. The zero eigenspace has dimension at least two, giving a
forbidden diagonalizable member. Consequently
$C=-\ell\ell^T/4+K$ with $K$ skew of rank two and
$\ell\notin\im K$.

Take $k$ spanning $\ker K$, so $k^T\ell\ne0$. The restriction of
$K$ to $\ell^\perp$ is nondegenerate since this plane complements
the radical. Choose a basis $g_2,g_3$ there with $g_2^TKg_3=-1$.
Let $G$ have rows $2k^T/(k^T\ell),g_2^T,g_3^T$.
Conjugating by $\diag(1,G)$ on the left and its inverse on the right
and putting $x=G^Tx'$ gives
$G\ell=2e_1$, $GCG^T=-E_{11}+E_{32}-E_{23}$, exactly $T_\star$.

Here is a rational certificate. Set $R_j=a_j b_j^T$ with
$R_{4+i}=E_{ii}$ for $1\le i\le4$ and
\[
\begin{array}{ccl}
 j&a_j^T&b_j^T\\\midrule
 1&(-10,0,-3,24)&(1,0,0,3)/24\\
 2&(-12,0,-9,0)&(-7,0,-6,-3)/36\\
 3&(-6,0,9,0)&(-13,0,12,-3)/72\\
 4&(1,-1,0,0)&(1,1,0,0).
\end{array}
\]
Multiplication gives
\begin{align*}
 I&=R_5+R_6+R_7+R_8, & X_1&=R_4+R_5+R_6,\\
 X_2&=R_1+R_2+R_3-3(R_5+R_7+R_8),&
 X_3&=(2R_2+4R_3)/3-3(R_5+R_7).
\end{align*}
\end{proof}

\section{A criterion for an eight-term decomposition}\label{sec:absorb}

\subsection{The cyclic algebra and its symmetric forms}
By Proposition~\ref{prop:der} we may choose a cyclic matrix $M\in W$.
Cyclicity is open by the minors in Lemma~\ref{lem:linear}.
Fix $W=\spn{I,M,A_1,A_2}$.

\begin{definition}[Cyclic algebra]
Put $m(z)=\det(zI-M)$ and $R=\kk[z]/(m)$. For a cyclic vector $v$
identify $R$ with $V$ by $h\mapsto h(M)v$. Write $L_h$ for
multiplication by $h$ on $R$, so $M=L_z$.
\end{definition}
A vector $h$ is cyclic precisely when $hR=R$, that is, when $h$ is a unit.
The centralizer of $M$ consists of these operators, since a commuting
operator is determined by its value at $1$. For an eigenvalue $\theta$ set
\[
 g_\theta=z-\theta,\qquad e_\theta=m/g_\theta\bmod m,\qquad
 \rho_\theta(x)=x(\theta),\qquad H_\theta=g_\theta R .
\]
Here $e_\theta$ denotes a socle vector when the index is an eigenvalue.
Every ideal is generated by a divisor of $m$ by lifting to $\kk[z]$.
The one-dimensional ideals are exactly $\kk e_\theta$, since
$x e_\theta=\rho_\theta(x)e_\theta$, and every nonzero ideal contains
one. The nonunits are the union of the $H_\theta$. In particular a
plane contains a cyclic vector precisely when it is contained in
none of these hyperplanes.

The symmetrizers $\Sigma_M=\{\omega=\omega^T:\omega M=M^T\omega\}$
are exactly the forms $\omega_\phi(x,y)=\phi(xy)$ for $\phi\in R^*$,
by transferring powers of $M$ between the arguments. Their radicals
are ideals, so nonsingularity means $\phi(e_\theta)\ne0$ at every root.
For a nonsingular form write $\pair{x}{y}=\phi(xy)$, $x^*=x^T\omega$,
and $A^*=\omega^{-1}A^T\omega$. For any ideal $J$,
$J^\perp=\Ann J$ since orthogonality also tests every multiple.
For a fixed nonsingular form we can choose the cyclic vector so that
$\phi$ extracts the cubic coefficient in the representative of degree
less than four. Indeed this coefficient functional gives a perfect
pairing by testing a polynomial of degree $j$ against $z^{3-j}$.
Any other perfect pairing is obtained by inserting a unit $h$ in
the product. Change the cyclic vector by $h^{-1/2}$, available by
taking square roots of the local constants and applying the finite
binomial series in the Chinese remainder factors.

\begin{definition}[Pfaffian pencil]
For $\omega\in\Sigma_M$ set
\[
 S_\omega(A)=\omega A-A^T\omega,\qquad
 q_\omega(s,t)=\Pf S_\omega(sA_1+tA_2),
\]
where $\Pf S=S_{12}S_{34}-S_{13}S_{24}+S_{14}S_{23}$.
The binary quadratic lives on $W/\spn{I,M}$, up to a volume factor.
\end{definition}
Since $S_\omega(A)(x,y)=\phi(xAy-yAx)$, the common kernel of
$A\mapsto S_\omega(A)$ over all forms is $\kk[M]$: take $x=1$ and
vary $\phi$.

When nonzero, take a representative $A$ of a projective root, including
a possible root at infinity, and choose $D$ transverse with
$\Pf S_\omega(D)\ne0$. At a simple root $S_\omega(A)$ has rank two,
as the Pfaffian has zero derivative at the zero matrix. Whenever the
rank is two, write $K=\ker S_\omega(A)$. In a basis beginning with
$K$, the coefficient of $\eta$ in $\Pf S_\omega(A-\eta D)$ is a
nonzero multiple of the only independent entry of $S_\omega(D)|_K$.
Thus at a double root $K$ is a maximal isotropic plane for $S_\omega(D)$
and
\begin{equation}\label{eq:Y}
              x\longmapsto Y_x=\omega^{-1}S_\omega(D)x
                    \quad\text{is an isomorphism } K\longrightarrow K^\perp.
\end{equation}
Adding a multiple of $A$ modulo $I,M$ to $D$ leaves $Y_x$ unchanged
on $K$. Scaling the transverse direction only scales this map.

\subsection{Resolvent coordinates}
\begin{lemma}[Condition (C2)]\label{lem:C2}
Fix a nonsingular $\omega$ and any $x\ne0$. For general $u$ the operator
$F=M-uu^*$ has four distinct eigenvalues $\mu_i$ disjoint from the
spectrum of $M$. The vectors $r_i=(M-\mu_i I)^{-1}u$ form an orthogonal
basis $R_u=[r_1|\cdots|r_4]$ with $u^*r_i=1$. All entries of
$p=R_u^{-1}x$ and their sum $\sigma=u^*x$ are nonzero.
\end{lemma}
\begin{proof}
Normalize $\phi$ to the cubic coefficient and write hats for the
representatives of degree at most three.
For an indeterminate $s$ one has
\[
\phi\big(y(s-z)^{-1}\big)=\frac{\widehat y(s)}{m(s)} .
\]
Indeed $(s-z)^{-1}$ is represented by $(m(s)-m(z))/((s-z)m(s))$, and the divided difference of $\widehat y$ has degree at most two in $z$. The rank-one determinant formula, obtained by multilinearity in the columns, now gives
\begin{equation}\label{eq:secular}
F=M-uu^*,\qquad \det(sI-F)=m(s)+\widehat{u^2}(s).
\end{equation}
Choose a unit $w$ with $\phi(wx)\ne0$ and set $u=tw$, $t\ne0$.
The roots form the fiber of $m/\widehat{w^2}$ over $-t^2$, disjoint
from the old spectrum by coprimality. Avoid the finitely many critical
values (characteristic zero) and the images of the zeros of
$\widehat{wx}$. Then all roots are simple and $\phi(ux)\ne0$.

At each remaining root $\mu_i$, put $r_i=(M-\mu_i I)^{-1}u$. We have
\[
u^*r_i=1,\qquad Fr_i=\mu_i r_i,\qquad
 r_i^*x=-\widehat{ux}(\mu_i)/m(\mu_i)\ne0 .
\]
Self-adjointness of $F$ gives orthogonality and nondegeneracy gives
$d_i=r_i^*r_i\ne0$. Thus $p_i=r_i^*x/d_i$ and $\one^Tp=u^*x$.
These are polynomial nonvanishings by the discriminant, resultants and
the pairing.
\end{proof}

Since $u=\sum_i r_i/d_i$ with $d_i=r_i^*r_i\ne0$, $u$ is cyclic for
$F$. Let $J_y$ commute with $F$ and send $u$ to $y$. This uniquely
specifies
\begin{equation}\label{eq:krylov}
 J_y=[y,Fy,F^2y,F^3y]\,[u,Fu,F^2u,F^3u]^{-1}
     =R_u\diag(r_i^*y)R_u^{-1}.
\end{equation}
In particular these maps are self-adjoint, commute with each other
and satisfy $J_yw=J_wy$.

\begin{lemma}[The residual operator]\label{lem:operator}
Put $B_j=R_u^T\omega jR_u$, $S_j=B_j-B_j^T$ for $j=A,D$, and
\[
 N_j(p)=B_j-\diag\big((p^TB_j)_i/p_i\big).
\]
For $x\in K$ satisfying Lemma~\ref{lem:C2}, with $p=R_u^{-1}x$,
\begin{equation}\label{eq:Tx}
          R_u\diag(p)N_A(p)R_u^{-1}=T_x=J_xA-J_{Ax}.
\end{equation}
This operator kills $x$ and maps into $u^\perp$.
\end{lemma}
\begin{proof}
Since $R_u^{-1}=\diag(1/d_i)R_u^T\omega$ and $A^*x=Ax$, we have
\begin{align*}
 R_u^{-1}J_x A R_u
 &=\diag(d_i p_i)\diag(1/d_i)R_u^T\omega A R_u=\diag(p)B_A,\\
 (p^TB_A)_i&=x^*Ar_i=(A^*x)^*r_i=r_i^*Ax,\\
 R_u^{-1}J_{Ax}R_u&=\diag\big((p^TB_A)_i\big).
\end{align*}
Subtract. The kernel and image assertions follow from
$N_A(p)p=S_Ap=0$ and $p^TN_A(p)=0$.
\end{proof}

\subsection{The three tests}
Since $u^*x\ne0$, the line killed by $T_x$ is complementary to its
target $u^\perp$. In this splitting,
\[
 V=\kk x\oplus u^\perp,\qquad
 T_x=\mat{0&0\\0&T_x|_{u^\perp}} .
\]
Thus only one zero must be removed, even if the restriction is singular.

\pagebreak[3]
\begin{definition}[Absorption data]
For a rank-two root (that is, $\rk S_\omega(A)=2$), choose a basis
$x,k$ of $K$ and a perturbation vector $u$ satisfying (C2) below.
Write $p_0=R_u^{-1}x$ and $k'=R_u^{-1}k$. The three tests are:
\begin{description}
\item[(C1)] The root is simple, or the following variant (C1$'$) holds.
The root is double and
\begin{equation}\label{eq:b}
                b=(k')^TN_A(p_0)\diag(p_0)S_Dp_0\ne0 .
\end{equation}
\item[(C2)] The data $u,x\in V$, $0\ne x\in K$, satisfy the conclusions
of Lemma~\ref{lem:C2}. Normalize $x$ by $u^*x=1$, so $\one^Tp_0=1$.
\item[(C3)] The \emph{quotient cubic}
$\det(sI-T_x)/s=\det(sI-T_x|_{u^\perp})$ has three distinct roots.
\end{description}
\end{definition}
Scaling $x$ scales $T_x$ and preserves the tests. A simple zero of
the quotient cubic is allowed.

\begin{proposition}[Rank-one absorption]\label{prop:abs}
If the three conditions hold simultaneously, $\Rk(W)\le8$.
\end{proposition}
\begin{proof}
We first spend five terms on $I,M$. The other two slices must then
share three terms. We arrange this by making them factor through
the same three-dimensional source and target.

\smallskip\noindent\emph{The five terms.}
Since $M=F+uu^*$ and $u^*R_u=\one^T$, the change of bases gives
\begin{align*}
 R_u^T\omega R_u&=\diag(d_i),\\
 R_u^T\omega M R_u&=\diag(\mu_i d_i)+\one\one^T .
\end{align*}
Modulo the four diagonal units and $\one\one^T$ we may therefore
replace $B_A,B_D$ by
\[
 L_1=N_A(p)-\eta N_D(p),\qquad L_2=H(p)+\eps N_D(p),
 \qquad H(p)=\diag(1/p_i)-\one\one^T .
\]
This change is reversible for $\eps\ne0$. We start at $\eps=0$,
where the second matrix is particularly simple.

\smallskip\noindent\emph{Common null vectors.}
Normalize $\one^Tp=1$. Both matrices already have left null row
$p^T$. Seek a right null vector $p-z$ with $\one^Tz=0$. Since
$N_j(p)p=S_jp$ and $H(p)p=0$, we obtain
\begin{align*}
 L_1(p-z)&=(S_A-\eta S_D)p-L_1z,\\
 L_2(p-z)&=-\diag(1/p_i)z+\eps(S_Dp-N_D(p)z).
\end{align*}
Solving the second equation first gives the system
\begin{equation}\label{eq:lift}
 \begin{aligned}
 \one^Tp&=1,\\
 (I+\eps\diag(p)N_D(p))z&=\eps\diag(p)S_Dp,\\
 G&=(S_A-\eta S_D)p-(N_A(p)-\eta N_D(p))z=0 .
 \end{aligned}
\end{equation}
Summing the middle equation gives $\one^Tz=0$ automatically.
Skew symmetry and $p^TL_1=0$ give $p^TG=0$, leaving just three
scalar equations in the last line.

\smallskip\noindent\emph{The residual pencil.}
Put $E=[e_1-e_4,e_2-e_4,e_3-e_4]$ and let $P$ take the first three
coordinates. The common right null line lets $L_i$ descend to
$\overline L_i$. For $i=1,2$ the square commutes:
\[
\begin{tikzcd}[column sep=large,row sep=large]
 \kk^3 \arrow[r,"C_i"] \arrow[d,"{[E]}"',"\sim"] &
 \kk^3 \\
 \kk^4/\kk(p-z) \arrow[r,"\overline L_i"'] &
 \ker p^T \arrow[u,"P"',"\sim"]
\end{tikzcd}
\qquad C_i=PL_iE .
\]
Indeed $\one^T(p-z)=1$ makes $\im E=\one^\perp$ a complement to
the null line, and $p_4\ne0$ makes $P$ invertible on the target.
To apply Lemma~\ref{lem:pencil} we require
\begin{equation}\label{eq:open}
         \det C_2\ne0,\qquad \disc_s\det(sC_2-C_1)\ne0 .
\end{equation}
At $(p,z,\eta,\eps)=(p_0,0,0,0)$ the system holds and
$H(p_0):\one^\perp\to\ker p_0^T$ has inverse $\diag(p_0)$.
Consequently
\[
 E C_2^{-1}C_1=\diag(p_0)N_A(p_0)E,\qquad
 (R_u E) C_2^{-1}C_1=T_x(R_u E)
\]
by \eqref{eq:Tx}. As $R_u E$ identifies $\kk^3$ with $u^\perp$,
(C3) gives \eqref{eq:open}. It remains to move off $\eps=0$.

\smallskip\noindent\emph{Lifting a simple root.}
Choose a plane $L\subset\one^\perp$ complementary there to the line
$\ker S_A\cap\one^\perp$. It complements $\ker S_A$ in four-space
since $\one^Tp_0=1$. Restrict $p$ to $p_0+L$. Solve the middle
equation of \eqref{eq:lift} by inversion, valid formally because the
constant matrix is $I$. It suffices to test $G$ against a basis of
$L$ and $k'$, as $p,k',L$ span and $p^TG=0$. Write $U$ for a basis matrix of $L$ and $p=p_0+Uq$.
At $\eps=0$ we have $z=0$, so the Jacobian at $q=0,\eta=0$ is
\[
 D_{(q,\eta)}\mat{U^TG\\(k')^TG}
 =\mat{U^TS_AU&-U^TS_Dp_0\\0&-(k')^TS_Dp_0}.
\]
The first block is invertible because $L$ complements the radical;
the last entry is nonzero at a simple root by the linear Pfaffian
coefficient. Call this matrix $J$ and put $\eps=s$. If a solution
through degree $r-1$ leaves error $s^r h$ modulo $s^{r+1}$, add
$-s^r J^{-1}h$ to $(q,\eta)$. Only the linearization at the base
point contributes at degree $r$. Starting with $r=1$ gives a
solution over $\kk[[s]]$.

\smallskip\noindent\emph{What changes at a double root.}
The scalar block vanishes but $U^TS_AU$ remains invertible. Apply the same recursion
by total degree to the two $L$ tests with parameters $\eta,\eps$.
At $\eps=0$ write $p=p_0+\eta y+O(\eta^2)$.
Then $S_Ay=S_Dp_0$, since the two sides agree against $L$ and both
kill $\ker S_A$ as rows by isotropy. The remaining equation is
\[
 (k')^TG=c\eta^2-b\eps+O(\eta^3,\eta\eps,\eps^2),\qquad
 c=-(k')^TS_Dy .
\]
Indeed $(k')^TS_A=0$ removes the variation of $p$ from the linear
$\eps$ coefficient, leaving \eqref{eq:b}. Also $p_0^TS_Dy=0$ by
$S_Ay=S_Dp_0$ and skew symmetry. If $c=0$, then $y$ belongs to the
$S_D$-orthogonal of $\ker S_A$, equal to $\ker S_A$ by maximal
isotropy. This contradicts $S_Dp_0\ne0$. Now put $\eps=s^2$ and $\eta=s\zeta$. The last test becomes
\[
 s^{-2}(k')^TG=c\zeta^2-b+O(s)=0 .
\]
At either solution of $c\zeta^2=b$ the derivative $2c\zeta$ is
nonzero by (C1$'$). The same recursion, now scalar, finishes the lift.

\smallskip\noindent\emph{Finite specialization.}
Clear denominators in \eqref{eq:lift}. Invert $\eps$, the $p_i$,
the determinants of the middle matrix and of $[p,k',L]$ (using a
basis of $L$), and both expressions in \eqref{eq:open} by adjoining
one inverse for their product. The formal solution gives a point
over $\kk((s))$: all factors except $\eps$ have nonzero constant
term. The ideal is therefore proper, so the weak Nullstellensatz
gives a point over $\kk$ with $\eps\ne0$.

\smallskip\noindent\emph{The three remaining terms.}
Let $U_p=(P|_{\ker p^T})^{-1}$ and $Q_z=P(I-(p-z)\one^T)$.
Since $EQ_z$ projects onto $\one^\perp$ along $p-z$, the square gives
$L_i=U_pC_iQ_z$. With $C_2^{-1}C_1=S\diag(\lambda_j)S^{-1}$,
formula \eqref{eq:pencil} lifts to
\[
 sL_2+tL_1=\sum_{j=1}^3(s+t\lambda_j)
          (U_p C_2 S e_j)(e_j^T S^{-1}Q_z).
\]
Recover $N_D=(L_2-H)/\eps$ and $N_A=L_1+\eta N_D$. Undoing the
basis changes gives the promised eight terms.
\end{proof}

\section{Degeneracies of the binary Pfaffian}\label{sec:pf}

\begin{proposition}\label{prop:pf}
Under the standing exclusions and generic cyclicity, either
$\Rk(W)\le8$ or for general $M$ and general nonsingular
$\omega\in\Sigma_M$ there is a root satisfying (C1) or (C1$'$),
with \eqref{eq:b} in the latter case nonzero for general admissible
$(u,[x])\in V\times\PP(K)$.
\end{proposition}

Write $q_\omega(s,t)=as^2+2b_0st+dt^2$ over the polynomial ring on
$\Sigma_M$. If $b_0^2-ad\not\equiv0$, a general $\omega$ yields simple
roots and (C1) holds. Otherwise every degeneracy falls into one of the
regimes summarized in Table~\ref{tab:pfaffian}. Two conceptual
mechanisms drive the entire analysis: the hyperplane characterization of
an identically zero Pfaffian (Lemma~\ref{lem:zero}) and the trilinear
double-root criterion (Lemma~\ref{lem:coef}). We prove both
line-by-line after establishing an auxiliary block construction used
repeatedly when varying $M$.

\begin{table}[t]
\centering
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.25\textwidth}>{\raggedright\arraybackslash}p{0.42\textwidth}>{\raggedright\arraybackslash}p{0.26\textwidth}@{}}
\toprule
Pfaffian regime & Structural reduction & Conclusion \\
\midrule
$q_\omega\equiv0$ for all $\omega$ &
Decomposable pencil $\Rightarrow$ multiplication plus rank~$1$, or exceptional family~\eqref{eq:exception} &
Lagrange bound or Schur splitting (Lemma~\ref{lem:zero}) \\
Moving double root $q_\omega=(s\ell_1+t\ell_2)^2$ &
Finite rank-$2$ lifts~\eqref{eq:finite}; generator $u_*\in U$ forces $\kk e_\lambda\subset K$ &
Common eigenline $\Rightarrow$ (C1$'$) \\
Fixed commuting root $[M,A]=0$ &
$\dim\ker([\cdot,\cdot])\ge2$ on $\bigwedge^2(W/\spn{I})$ yields central $H\in W\setminus\kk I$ &
Eigenline, pencil, or Lemma~\ref{lem:block} \\
Fixed noncommuting root failing~(C1$'$), $\dim H=4$ &
Four independent rank-$2$ lifts $B(M)$ from Lemma~\ref{lem:coef} and~\eqref{eq:ideals} &
$4\times2=8$ terms directly \\
Same, $\dim H=3$ &
Adjugate on $\PP(H)$ factors on $\overline{\mathcal B}$; apply Lemma~\ref{lem:one} &
Common null line (Corollary~\ref{cor:line}) \\
Same, $\dim H=2$ &
$K_*=\ker B_1\cap\ker B_2$, $U_*=\im B_1+\im B_2$ preserved by $N$ &
Eigenline or invertible $B_1+B_2$ \\
Same, $\dim H=1$ &
Single rank-$2$ lift $B$; $K=\ker B$ and $U=\im B$ are $W$-invariant &
Eigenline, block diagonal, or Lemma~\ref{lem:block} \\
\bottomrule
\end{tabular}
\caption{Degenerate regimes of the binary Pfaffian $q_\omega$ in Proposition~\ref{prop:pf}, where $H=\spn{B(M)}$ is the span of the rational rank-two lifts arising from a persistent failure of~(C1$'$).}
\label{tab:pfaffian}
\end{table}

\begin{lemma}[Equal diagonal blocks]\label{lem:block}
Suppose $W$ preserves a plane, contains a rank-two matrix $B$ whose
kernel and image are that plane, and the two diagonal blocks of each
member have the same characteristic polynomial. Then $\Rk(W)\le8$.
\end{lemma}
\begin{proof}
In block upper-triangular coordinates write the diagonal maps on
$W/\spn{B}$ as $X,Z$. If either has image of dimension at most two, it
has a common right or left eigenvector, giving Corollary~\ref{cor:line}.
Otherwise each identifies $W/\spn{B}$ with a three-space containing
$I_2$ whose traceless plane is trace-orthogonal to a nonsingular line
in $\mathfrak{sl}_2$ (a singular generator would be conjugate to
$E_{12}$ and force an upper-triangular plane with a common eigenvector).
Conjugating that line to $\smat{0&1\\-1&0}$ makes both images $\Sym_2$.
The induced identification on traceless matrices
$\smat{a&b\\b&-a}$ preserves trace and determinant, hence the form
$a^2+b^2$, so it is induced by conjugation by an orthogonal matrix
(acting by $\xi^{\pm2}$ on $a\pm ib$, possibly transposed by
$\diag(1,-1)$). Taking a square root via block-diagonal conjugation
makes the two diagonal blocks identical while keeping $B$ supported in
the upper right block as an invertible $H\in\GL_2$.

A linear section $W\to\Sym_2$ then puts $W$ in the form
\[
\begin{pmatrix}X&Y(X)+tH\\0&X\end{pmatrix},
 \qquad X=X^T,\quad H\in\GL_2.
\]
Decompose $H=H_1+H_2$ into two rank-one matrices and pick three
distinct directions $v_i\in\kk^2$ avoiding the column and row lines of
$H_1$, with $0\ne w_i\perp v_i$. By Vandermonde the $v_iv_i^T$ span
$\Sym_2$. For each $i$, the space $\{v_ir^T+uv_i^T\}=\{Z:w_i^TZw_i=0\}$
has dimension three and misses $H_1$ since $w_i^TH_1w_i\ne0$. Writing
$Y(v_iv_i^T)=v_ir_i^T+uv_i^T+\lambda_i H_1$, the six rank-one matrices
\[
 \binom{v_i}{0}\begin{pmatrix}v_i^T&r_i^T\end{pmatrix},
 \qquad
 \binom{u_i}{v_i}\begin{pmatrix}0&v_i^T\end{pmatrix}
 \qquad (1\le i\le3)
\]
together with $H_1,H_2$ in the upper right block span $W$.
\end{proof}

\subsection{The identically zero Pfaffian}
\begin{lemma}\label{lem:zero}
If $q_\omega$ vanishes identically for all $\omega\in\Sigma_M$ at a
cyclic $M$, then $\Rk(W)\le8$.
\end{lemma}
\begin{proof}
For each $A\in W$ the skew forms $S_{\omega_\phi}(A)$ are decomposable,
so by polarization any two wedge to zero. Their supporting planes meet
pairwise and therefore either lie in a common three-space or share a
common line. Translated to multiplication in $R$, every $A\in W$
satisfies one of two alternatives:
\begin{align*}
 &xAy=yAx\quad(x,y\in E)\quad\text{for some hyperplane }E,\\
 &kAy=yAk\quad(y\in R)\quad\text{for some }k\ne0 .
\end{align*}
The first condition is closed in $A$, asking for a common nonzero
solution $v$ of $v\wedge S_{\omega_\phi}(A)=0$ over a basis of $\phi$,
with $E=\ker v$.

We show that the second alternative reduces to the first or a common
eigenline. Subtracting $L_{A(1)}$ yields a map $D:R\to J=\Ann(k)$
killing $k$. If $\dim kR\ge3$ then $\rk D\le1$, giving the first
condition; if $\dim kR=1$ then $k\in\kk e_\lambda$ is an eigenline
preserved by $A$. If $\dim kR=2$, a general $D:R\to J$ killing $k$ has
$D(kR)=\kk w$ with $wR=J$. Choosing a nonzero functional $\ell$ on $J$
killing $w$, the map $J\to(R/kR)^*$, $h\mapsto\ell L_h$, is injective
(otherwise a nonzero ideal would lie in $\kk w$), hence an isomorphism
between two-spaces. Solving $\ell L_h=\ell D$ gives
$\im(D-L_h)\subset\kk w$, so the first condition holds generically and
therefore for all such $D$ by closedness. By irreducibility of $W$ and
the eigenline exclusion, the hyperplane condition holds throughout $W$.

If $E$ contains a unit $x$, then $A-L_{Ax/x}$ vanishes on $E$, so
$A=L_{Ax/x}+uv$. Otherwise $E=H_\lambda$ for some eigenvalue $\lambda$
of $M$. Suppressing the subscript $\lambda$ on $g,e,\rho$, the complete
solution is
\begin{equation}\label{eq:exception}
             A=L_h+c\Delta_\lambda+u\rho+ev ,
\end{equation}
where $\Delta_\lambda$ is the local backward shift in powers of
$z-\lambda$ (zero on other factors, omitted at a simple root; in upper
Jordan coordinates it is $J_{n_\lambda}(0)^T$ on the $\lambda$-block,
with $u\rho$ on its last column and $ev$ on its first row). Indeed
$gA(gy)=gyA(g)$ forces $A(gy)-yA(g)\in\kk e$. At a multiple root,
$g\Delta_\lambda$ acts on $H_\lambda$ as local projection, so
subtracting a multiple of $\Delta_\lambda$ puts $A(g)\in gR$, and a
multiplication makes $A(g)=0$, leaving a map sending $H_\lambda$ into
$\kk e$. At a simple root the complementary idempotent determines the
multiplication on the other factors directly.

If $W$ lies in none of the finitely many families \eqref{eq:exception},
pick two general slices $A=L_h+uv$ completing $I,M$. On each Jordan
block of length $n$, polynomial multiplication modulo $(z-\lambda)^n$
uses $2n-1$ terms by evaluation--interpolation at $2n-1$ points. With
at least two blocks, multiplication uses at most six terms, leaving two
for the rank-one corrections. For a single block of length~$4$
(shifted to $\lambda=0$), if $A_{41}=\rho(u)v(e)\ne0$, evaluating the
characteristic polynomial of $M+s^4A$ at $sy$ gives leading part
$s^4(y^4-A_{41})$, whose four simple roots lift to a forbidden
diagonalizable pencil; hence $A_{41}=0$ generically, yielding a common
right or left eigenline by Corollary~\ref{cor:line}.

Finally, suppose $W$ lies in \eqref{eq:exception} for one $\lambda$.
At a multiple $\lambda$, if $c=0$ on all of $W$ then both eigenlines
at $\lambda$ are common. Otherwise a general $A$ has $c\ne0$, and a
Schur-complement expansion of $M+s^2A$ at $\lambda+sy$ (conjugating the
local block by $\diag(1,s,\dots,s^{n_\lambda-1})$) reduces the
$\lambda$-cluster to $yI-J_{n_\lambda}(0)-cJ_{n_\lambda}(0)^T$, whose
determinants $y^2-c$, $y(y^2-2c)$, $y^4-3cy^2+c^2$ are separable for
$c\ne0$. For any other multiple block $\mu$ of length $m\in\{2,3\}$,
denote by $p$ the column from the last coordinate of the $\lambda$-block
into the $\mu$-block and by $r$ the row from the $\mu$-block to the
first coordinate of the $\lambda$-block. Eliminating the other blocks
at $\mu+td+s^jy$ with $t=s^m$ ($j=2$ if $n_\lambda=1$; $j=3$ if
$n_\lambda=m=2$) reduces the local determinant to
$y^m-\gamma_0(0,0)\,r_1p_m$ with $\gamma_0(0,0)\ne0$; the explicit
block-by-block coordinate verification is routine. Hence either all
multiple clusters split via ramified lifting in $\kk[[s]]$ (giving a
forbidden pencil), or $r_1p_m\equiv0$ on $W$, which produces a common
right or left eigenline at $\mu$ and finishes by
Corollary~\ref{cor:line}.
\end{proof}

\subsection{Testing the coefficient at a double root}
Return to a nonzero degenerate Pfaffian $q_\omega=as^2+2b_0st+dt^2$
with $b_0^2=ad$. If $ad=0$ the double root is fixed; otherwise
$g=\gcd(a,d)$ divides $b_0$ and unique factorization gives
$q_\omega=g(\ell_1 s+\ell_2 t)^2$ up to scale, leaving either a fixed
root or a moving double root $q_\omega=(s\ell_1(\omega)+t\ell_2(\omega))^2$
with independent linear forms $\ell_1,\ell_2$. (Direct substitution of
the anti-diagonal symmetrizer basis shows that moving roots arise only
for Jordan block lengths $4$ and $2,2$.)

Suppose $\dim K=2$ and use the notation of Section~\ref{sec:absorb}.
Define a symmetric trilinear form
\[
 \mathcal B_u(v,w,Y)=\pair{J_v w}{Y}
 =\sum_i \frac{(r_i^*v)(r_i^*w)(r_i^*Y)}{d_i},\qquad
 H=x\odot Ak-k\odot Ax\in\Sym^2 R .
\]
Use $\mathcal B_u(v\odot w,Y)=\mathcal B_u(v,w,Y)$.
The coefficient in \eqref{eq:b} is exactly $\mathcal B_u(H,Y_x)$:
the $i$th entry of $(k')^TN_A(p_0)\diag(p_0)$ is
$((r_i^*Ak)(r_i^*x)-(r_i^*Ax)(r_i^*k))/d_i$ by $A^*|_K=A|_K$,
and $(S_Dp_0)_i=r_i^*Y_x$. Changing the basis $x,k$ of $K$
multiplies $H$ by its determinant. Hence by \eqref{eq:Y} and density
before normalization, identical vanishing over the admissible pairs
is equivalent, for one fixed basis, to
\begin{equation}\label{eq:vanish}
       \mathcal B_u(H,Y)=0\qquad\text{for general }u
                      \text{ and all }Y\in K^\perp .
\end{equation}

\begin{lemma}[Double-root coefficient]\label{lem:coef}
Condition \eqref{eq:vanish} is equivalent to the existence of
$\alpha,\beta\in\kk$ such that
\begin{equation}\label{eq:kill}
(A-\alpha I-\beta M)K=0 .
\end{equation}
In particular if the coefficient vanishes identically then there is a
lift of the root in $W$ of rank at most two. Under the rank-one
exclusion it has rank two, kernel $K$ and image $K^\perp$.
\end{lemma}
\begin{proof}
Let $\pi:\Sym^2 R\to R$ be multiplication and define
\[
\partial(v\wedge w)=Mv\odot w-v\odot Mw.
\]
Modulo $\im\partial$ one transfers powers of $z$ between factors to
leave $1\odot h$, so $\im\partial=\ker\pi$ has dimension six and
$\partial$ is injective. Orthogonal expansion and $Mr_i=\mu_i r_i+u$
yield the exact identities
\begin{equation}\label{eq:partial}
\begin{split}
 \mathcal B_u(u,v,w)&=\langle v,w\rangle,\\
 \mathcal B_u(\partial(v\wedge w),Y)
   &=\langle u,v\rangle\langle w,Y\rangle-
     \langle u,w\rangle\langle v,Y\rangle.
\end{split}
\end{equation}
In particular the second expression is alternating in $u,Y$.
For general nonzero $s$ we also have the scaling law
\begin{equation}\label{eq:scale}
\mathcal B_{su}(v,w,Y)
   =s\,\mathcal B_u(v,w,Y)+(s^{-1}-s)\phi(vwY/u),
\end{equation}
since the difference $\mathcal B_{su}-s\mathcal B_u$ kills $\partial$ by
\eqref{eq:partial}, hence factors symmetrically through the triple
product and is fixed by its value on $(u,v,w)$.

Write $H=1\odot h+\partial P$ with $h=\pi H$. Equations \eqref{eq:vanish}
and \eqref{eq:scale} imply $\phi(hY/u)=0$ for all $Y\in K^\perp$ and
general units $u$, so $hR\subset K$. We prove $h=0$.
Suppose $h\ne0$ and let $d$ be its monic minimal annihilator, of degree
$\dim hR\in\{1,2\}$, with $(hR)^\perp=d(M)R$. For $Y=d(M)v\in K^\perp$,
move $M$ off $v$ onto $h$ via \eqref{eq:partial}. The surviving
expression is linear in $u$, so we may specialize it to $u=Y$, where
the contribution of $\partial P$ vanishes by alternation.
\begin{itemize}
\item If $d=z-\lambda$, before specialization we obtain
$\langle u,v\rangle\phi(h)-\langle u,h\rangle\phi(v)$ with
$\phi(h)\ne0$ (since $h$ generates a minimal ideal). At $u=Y$ condition
\eqref{eq:vanish} forces $\langle Y,v\rangle=0$ on $K^\perp$, making
the two-plane $K^\perp$ totally isotropic for the nondegenerate
symmetric pairing $(d(M)v,d(M)w)\mapsto\langle d(M)v,w\rangle$ on the
three-space $d(M)R$, impossible.
\item If $d=z^2+d_1z+d_0$, then $K=hR$, $K^\perp=d(M)R$, and applying
\eqref{eq:partial} twice gives
\[
\begin{split}
 \mathcal B_u(1,h,d(M)v)={}&
   \langle u,v\rangle\phi((M+d_1I)h)+\langle u,Mv\rangle\phi(h)\\
   &-\langle u,(M+d_1I)h\rangle\phi(v)-\langle u,h\rangle\phi(Mv).
\end{split}
\]
At $u=Y=d(M)v$ the last two terms vanish, so with
$l(z)=\phi((M+d_1I)h)+z\phi(h)$ condition \eqref{eq:vanish} gives
$\langle d(M)v,l(M)v\rangle=0$ for all $v$. Polarization yields
$d(M)l(M)=0$, whence $l=0$ as $\deg m=4$. Then $\phi$ kills $h,Mh$ and
thus the entire ideal $hR$, contradicting nonsingularity.
\end{itemize}

Therefore $H=\partial P$. By \eqref{eq:partial}, \eqref{eq:vanish}
states that contracting $P$ by every covector annihilating $K$ gives
zero, so $P\in\bigwedge^2 K$ and $H=\beta(x\odot Mk-k\odot Mx)$. In
$\Sym^2 R$, $x\odot(A-\beta M)k=k\odot(A-\beta M)x$ forces
$(A-\beta M)k=\alpha k$ and $(A-\beta M)x=\alpha x$ with the same
$\alpha$, proving \eqref{eq:kill} (and the converse follows directly
from \eqref{eq:partial}). Finally $B=A-\alpha I-\beta M$ satisfies
$BK=0$ and $S_\omega(B)K=0$, hence $\im B\subset K^\perp$; under the
standing exclusions its rank is two.
\end{proof}

\subsection{Moving and fixed double roots}
We now complete the remaining rows of Table~\ref{tab:pfaffian}. Observe
first that for any fixed root representative $A$ only finitely many
pairs $(\alpha,\beta)$ satisfy
\begin{equation}\label{eq:finite}
\rk(A-\alpha I-\beta M)\le2 ,
\end{equation}
since the rank-at-most-two locus in $\PP\spn{I,M,A}$ misses
$\PP\spn{I,M}$ (each eigenspace of $M$ is a line) and cannot contain a
curve.

\paragraph{Moving roots.}
Write $q_\omega=(s\ell_1(\omega)+t\ell_2(\omega))^2$ with $\ell_1,\ell_2$
independent. The skew form at a general moving root cannot vanish
(else $S_\omega(A_i)=\ell_i(\omega)S$ with $S$ invertible, whereas
testing at $\rho_\lambda^T\rho_\lambda$ forces $\ell_1=\ell_2=0$ and a
common left eigenvector), so the general root has skew rank two.

Suppose the double-root coefficient vanishes identically. For general
$[s:t]$ put $A=sA_1+tA_2$ and restrict $\phi$ to the root hyperplane
$\mathcal H_A=\{\phi:s\ell_1(\omega_\phi)+t\ell_2(\omega_\phi)=0\}$.
By Lemma~\ref{lem:coef} and \eqref{eq:finite}, one fixed rank-two lift
$B=A-\alpha I-\beta M$ works densely on $\mathcal H_A$, giving
\begin{equation}\label{eq:KU}
K=\ker B,\qquad U=\im B,\qquad
                  \phi(KU)=0\quad(\phi\in\mathcal H_A).
\end{equation}
Thus $\dim KU\le1$; also $KU\ne0$ (else $S_\omega(B)K=0$ for all
$\omega$, impossible for a moving root) and $KU$ is not an ideal
(as $\mathcal H_A$ contains nonsingular forms). Hence $J=RU$ is a
proper ideal ($U$ contains no unit) of dimension three (if $\dim J=2$
then $U=J$ makes $KU$ an ideal). A generator $u_*\in U$ of $J$ has
$\dim u_*K\le\dim KU=1$, forcing $\ker L_{u_*}=\kk e_\lambda\subset K$.
Thus $Ae_\lambda\in\kk e_\lambda$ for general $[s:t]$; by finiteness of
eigenlines of $M$, one $e_\lambda$ is preserved by all of $W$,
contradicting Corollary~\ref{cor:line}. This establishes~(C1$'$) for
moving roots.

\paragraph{Fixed roots and variation of $M$.}
At a fixed root $A$, either $[M,A]=0$ (skew form identically zero) or
the skew rank is generically two. In the latter case, if the
double-root coefficient vanishes identically, applying \eqref{eq:finite}
and \eqref{eq:KU} with all of $R^*$ in place of $\mathcal H_A$ produces
a rank-two lift $B$ with
\begin{equation}\label{eq:ideals}
K=\ker B,\qquad U=\im B,\qquad KU=0 .
\end{equation}
Counting dimensions in $U\subset\Ann(RK)$ forces $RK=K$ and
$U=\Ann K$, so both $K$ and $U$ are $M$-invariant ideals.

Now vary the cyclic slice $M\in W$ while keeping $I$ fixed. Choosing
cyclic coordinates and a basis of $\Sigma_M$ rationally on a dense open
set by Gaussian elimination, all Pfaffian, double-root, and linear
consistency tests \eqref{eq:kill} become polynomial conditions; by
\eqref{eq:finite}, a persistent fixed noncommuting lift $B=B(M)$ is
rational in $M$ (and the coefficient test \eqref{eq:kill} is open in
the symmetrizer parameters). Two generic failure modes remain.

\smallskip\noindent\emph{Commuting root for general $M$.}
On $E=W/\spn{I}$ (dimension three), the commutator defines a linear map
$\bigwedge^2 E\to\End(V)$ whose kernel meets $m\wedge E$ for general
$m\in E$. Every bivector in $\bigwedge^2 E$ is decomposable, so a
one-dimensional kernel would meet $m\wedge E$ only on a single plane.
Hence the kernel has dimension at least two and contains $h\wedge E$
for some nonzero $h\in E$; a lift $H\in W\setminus\kk I$ commutes with
all of $W$. Excluding common eigenlines, rank-one slices, and
diagonalizable pencils leaves $B=H-\lambda I$ nilpotent of Jordan type
$(3,1)$ (where $\im B^2$ is a common invariant line) or $(2,2)$ (where
$B=\smat{0&I_2\\0&0}$ puts its commutant in equal-diagonal-block form,
giving eight terms by Lemma~\ref{lem:block}).

\smallskip\noindent\emph{Rank-two lift for general $M$.}
Let $\mathcal B$ be the projective family $\{[B(M)]\}$ from
\eqref{eq:ideals} on the dense open set, with irreducible closure
$\overline{\mathcal B}$ and linear span $H=\spn{B(M)}$. By
\eqref{eq:ideals},
\begin{equation}\label{eq:preserve}
M(\ker B(M))\subset\ker B(M),\qquad
       M(\im B(M))\subset\im B(M).
\end{equation}
Splitting by $\dim H$ resolves every case (Table~\ref{tab:pfaffian}):
\begin{itemize}
\item $\dim H=4$: four independent rank-two matrices directly give
eight rank-one terms.
\item $\dim H=3$: every pair of lifts spans a singular pencil by
Lemma~\ref{lem:pencil}, so the determinant vanishes on infinitely many
secants of $\overline{\mathcal B}\subset\PP(H)$ and hence on all of
$H$; thus $W=\kk I\oplus H$. Generic rank $\le2$ on $H$ contradicts
cyclicity. For generic rank~$3$, $\overline{\mathcal B}$ is a nonlinear
irreducible plane curve on which the cubic adjugate of $H$ vanishes;
dividing out its common factor of degree $\ge2$ leaves a rank-one
linear-or-constant matrix family, so Lemma~\ref{lem:one} and
Corollary~\ref{cor:line} give a common null line.
\item $\dim H=2$: write $H=\spn{B_1,B_2}$ and $W=\spn{I,N}\oplus H$;
all nonzero elements of $H$ have rank two. Setting
$K_*=\ker B_1\cap\ker B_2$ and $U_*=\im B_1+\im B_2$, density and
\eqref{eq:preserve} force $NK_*\subset K_*$ and $NU_*\subset U_*$.
If $K_*\ne0$ or $U_*\ne V$, an eigenvector of $N|_{K_*}$ or
$N^T|_{U_*^\perp}$ is common to $W$; otherwise $B_1+B_2$ is invertible,
contradicting singularity of $H$.
\item $\dim H=1$: a single lift $B$ has $K=\ker B$ and $U=\im B$
preserved by all of $W$ via \eqref{eq:preserve}. If $\dim(K\cap U)=1$,
that line gives a common eigenvector; if $K\oplus U=V$, eight block
matrix units suffice; if $K=U$, then $K=K^\perp$ under a nonsingular
symmetrizer identifies $V/K\cong K^*$, forcing equal diagonal
characteristic polynomials throughout $W$ and yielding eight terms by
Lemma~\ref{lem:block}.
\end{itemize}
Combining Lemma~\ref{lem:zero}, the simple-root alternative, and the
moving and fixed double-root analyses proves Proposition~\ref{prop:pf}.

\section{The quotient cubic for a cyclic vector}\label{sec:cubic}

\begin{proposition}\label{prop:cubic}
Fix $M,\omega,A$ as in Section~\ref{sec:absorb}, with $\dim K=2$.
Fix a cyclic vector $x\in K$. Condition (C3) fails identically for
admissible $u$ if and only if
\begin{equation}\label{eq:rankone}
       \rk(A-a_0I-b_1M)=1\quad\text{for some }a_0,b_1\in\kk .
\end{equation}
Thus under the standing exclusions (C2) and (C3) hold together for
general $u$.
\end{proposition}

We work with the cubic coefficient functional $\phi$ throughout and
leave $x$ unnormalized, exploiting the linear dependence of $J_y$ on
the perturbation parameters to isolate the leading part of the quotient
cubic.

\subsection{A polynomial formula}
In $R=\kk[z]/(m)$ define the symmetric bilinear quotient $Q$ by
polynomial division $\widehat v\,\widehat w=\widehat{vw}+mQ(v,w)$
($\deg Q(v,w)\le2$). For $u,f\in R$ set
\begin{equation}\label{eq:J}
          \J_y w=fyw+yQ(u,w)+wQ(u,y)-uQ(y,w).
\end{equation}
Then $\J_yw=\J_wy$ and $\J_yu=(uf+Q(u,u))y$. Reducing $zb$ before
division gives $zQ(a,b)-Q(a,zb)=\phi(b)a-\phi(ab)$, and applying this
twice yields
\begin{equation}\label{eq:comm}
          [M,\J_y]=uy^*-yu^*,\qquad
          \J_y M-\J_{My}=yu^*-\phi(uy)I .
\end{equation}
Taking adjoints shows that $\J_y-\J_y^*$ commutes with $M$, hence is
both self-adjoint and skew-adjoint, so $\J_y^*=\J_y$. When
$uf+Q(u,u)=1$, we have $[F,\J_y]=0$ and uniqueness in \eqref{eq:krylov}
gives $\J_y=J_y$.

Set $\TT=\J_xA-\J_{Ax}$ (so $\TT x=0$) and consider the irreducible
locus
\begin{equation}\label{eq:inc}
    \mathcal X=\{(u,f):u\in R^\times,\ f=(c-Q(u,u))/u,\ c\in\kk\},
\end{equation}
on which $u^*\TT=c\,x^*(A-A^*)=0$. Scaling $(u,f)$ by $c^{-1/2}$ for
$c\ne0$ recovers the actual perturbation. By linearity of \eqref{eq:J}
and Lemma~\ref{lem:C2}, identical failure of~(C3) on admissible data is
equivalent to identical vanishing of the quotient discriminant of $\TT$
on $\mathcal X$.

\subsection{Rigidity of a repeated eigenvalue}
\begin{lemma}\label{lem:row}
Let $\pi:R\to R/\kk 1$ be the quotient. If a polynomial row $b(w)$
annihilates $w^{-1}$ for every unit, it has the form
$a(w)\pi L_w$ with $a$ polynomial. For a homogeneous row of degree
one, $a$ is constant.
\end{lemma}
\begin{proof}
The map $\pi L_w$ has rank three and kernel $\kk w^{-1}$ on units, and
retains rank three whenever $\gcd(\widehat w,m)$ has degree at most
one (since $wR$ misses~$1$). Its rank drops only in codimension two, so
no irreducible polynomial divides all maximal minors; Cramer's rule
therefore yields a polynomial $a(w)$, constant when $\deg b=1$.
\end{proof}

\begin{lemma}[Removal of poles]\label{lem:rigid}
If the quotient cubic of $\TT$ has a repeated root identically on
$\mathcal X$, that root is the restriction of a linear form in $(u,f)$.
\end{lemma}
\begin{proof}
Set $t=\tr\TT$ and center the quotient cubic at $t/3$ as
$s^3-3Ps-2B_3$, where $6P=\tr(\TT-tI/3)^2-(-t/3)^2$ and
$6B_3=\tr(\TT-tI/3)^3-(-t/3)^3$. At a triple root the repeated root is
$t/3$; otherwise the centered roots are $-L,-L,2L$ with $P=L^2$,
$B_3=L^3$, so $L=B_3/P$ is rational.

Set $N(u)=\det L_u$. By \eqref{eq:inc} and unique factorization,
$L\in\kk[u,c,1/N(u)]$ has degree at most one in $c$:
$L=c\,a(u)+b(u)$. The $c$-leading term satisfies
$a(u)^2=P(0,u^{-1})$, so replacing $u$ by $w^{-1}$ gives
$a(u)=\ell(u^{-1})$ for a linear form $\ell$, and $d(u)=L-\ell(f)$ is
independent of $c$. For each irreducible factor of $N(u)$, choose a
maximal minor of $\pi L_u$ not divisible by that factor (as in
Lemma~\ref{lem:row}) and solve $\pi L_u f=-\pi Q(u,u)$ to obtain a
rational section $f_{\mathrm{sec}}(u)$ regular along that factor and
lying in $\mathcal X$. By
$(d(u)+\ell(f_{\mathrm{sec}}(u)))^2=P(u,f_{\mathrm{sec}}(u))$, $d$ has
no pole there. Hence $d$ is polynomial, and homogeneity of $L=B_3/P$
makes $t/3-L$ linear in $(u,f)$.
\end{proof}

\subsection{The leading operator}
Assume a persistent collision for a fixed unit $x\in K$. Define
$b=(Ax)/x\in R$ and $G=A-L_b$, so $Gx=G^*x=0$ and
\begin{equation}\label{eq:leading}
\mathcal T=c\,L_{x/u}G+T_0(u),
\end{equation}
where $T_0$ is the value at $c=0$. By Lemma~\ref{lem:rigid} the
repeated root is affine in $c$ with slope linear in $s=x/u$; dividing
by $c$ and sending $1/c\to0$ shows that the quotient cubic of $L_sG$
has a repeated root linear in $s$. Note $G\ne0$ since $A\ne A^*$.

We record two identities verified directly from \eqref{eq:J} and
\eqref{eq:comm}. First, for nonzero $a,d\perp x$ with $ad=0$, write
$P_a=\widehat{xa}$ and $P_d=\widehat{xd}$ (degree at most two), so
$P_aP_d=km$ for a nonzero scalar $k$; comparing polynomial parts at
infinity yields
\begin{equation}\label{eq:outer}
d^*\mathcal J_x a=k\,\phi(u/x).
\end{equation}
Second, for $b=b_0+b_1z+\beta z^2+\gamma z^3$, set
$\sigma_i=\phi(uz^ix)$, $\sigma=\sigma_0$, $C=\beta M+\gamma M^2$, and
$\kappa=b_1\sigma+\beta\sigma_1+\gamma\sigma_2$. Telescoping the second
identity of \eqref{eq:comm} shows that on $u^\perp$ the contribution of
$L_b$ to $\TT$ is $D_b-\kappa I$, where
\begin{equation}\label{eq:Db}
D_b=-\sigma C-\gamma\sigma_1 M+xu^*C+\gamma Mx\,u^*M
\end{equation}
maps $V$ into $u^\perp$; in particular subtracting $b_0I+b_1M$ only
shifts all three eigenvalues equally.

\subsection{Excluding ranks three and two for the difference}
\emph{Rank three.} Here $\adj G\propto xx^*$, so the product of the
three quotient eigenvalues of $L_sG$ is a nonzero multiple of
$N(s)\phi(x^2/s)$. Inversion shows the second factor is square-free on
units, and at a generic point of any hyperplane $s(\theta)=0$ we have
$\adj L_s\propto e_\theta e_\theta^*$ with $e_\theta^*x=x(\theta)\ne0$,
so no linear factor of $N(s)$ divides the cubic. Thus $N(s)\phi(x^2/s)$
is square-free, ruling out a repeated linear root.

\emph{Rank two.} Factor $G=U_0V_0^*$ of column rank two. The nonzero
quotient eigenvalues of $L_sG$ are those of $V_0^*L_sU_0$. Setting
$\ker G=\spn{x,y}$ and $\ker G^*=\spn{x,w}$, singularity at a unit $s$
has determinant $\phi(hx^2)\phi(hwy)-\phi(hxy)\phi(hwx)$ ($h=s^{-1}$),
which is nonzero since $x$ is a unit. Hence every $V_0^*L_sU_0$ has a
repeated root, so its traceless part is a linear space of nilpotents
and simultaneously upper-triangularizes:
\begin{equation}\label{eq:triangular}
G=ab'{}^*+hd^*,\qquad
 V_0^*L_sU_0=
 \begin{pmatrix}\phi(sg)&\phi(sb'h)\\0&\phi(sg)\end{pmatrix},
 \qquad ad=0,\qquad g=ab'=hd\ne0,
\end{equation}
with $a,h,b',d\perp x$. The $(1,2)$-entry cannot vanish identically,
else every $a'\in\im G$ would have $\widehat{xa'}$ dividing $m$, which
cannot cover a plane. For generic $u$ put $s=x/u$, $i=sa$, and
$\tau=\phi(sg)\ne0$; on $u^\perp$ the leading operator has a single
size-two Jordan block at $\tau$ with right eigenvector $i$ and left
eigenvector $d^*$, so its adjugate at $\tau$ is a nonzero multiple of
$id^*$. Differentiating the characteristic determinant of
$L_sG+\epsilon T_0(u)$ at $\epsilon=1/c=0$ along the persistent root
$\tau+\epsilon\rho$ yields $d^*T_0(u)i=0$. Substituting $Gi=\tau a$,
\eqref{eq:Db}, and \eqref{eq:outer} gives
\[
 0=\gamma\,\phi(zxa)\phi(zxd)+k\,\phi(xg/u)\phi(u/x).
\]
Evaluating on the hyperplane $\phi(u/x)=0$ (which contains $x$) kills
the first term, contradicting $k\phi(xg/u)\phi(u/x)\not\equiv0$.

\subsection{The rank-one difference}
Write $G=ad^*$ with $a,d\perp x$ nonzero, and set $g=xad$, $i=xa/u$,
$\tau=d^*i=\phi(g/u)$, $\alpha=\phi(zxa)$, $\delta=\phi(zxd)$, and
$n=\dim(gR)$. Shifting by $\kappa I$ on $u^\perp$ turns
\eqref{eq:leading} into
\begin{equation}\label{eq:update}
D_b+(j+ci)d^*,\qquad j=\mathcal J_xa\big|_{c=0}.
\end{equation}
Since the repeated root has $c$-slope equal to a repeated eigenvalue of
$id^*$ on $u^\perp$ (hence zero), the square of the common linear factor
divides the $c$-coefficient of $\det(sI-D_b|_{u^\perp}-(j+ci)d^*)$,
namely
\begin{equation}\label{eq:cofactor}
d^*\adj(sI-D_b|_{u^\perp})i .
\end{equation}

\smallskip\noindent\emph{The case $n=0$.}
Here $\tau=0$ and $P_aP_d=km$, so $\alpha\delta=k\ne0$. Because
\eqref{eq:cofactor} has degree at most one yet admits a square factor,
it vanishes identically; expanding $d^*(sI-D_b)^{-1}i=0$ at $s=\infty$
using \eqref{eq:Db} gives $\gamma\alpha\delta=0$ at $s^{-2}$ and
$-\beta^2\sigma\alpha\delta=0$ at $s^{-3}$, forcing $\gamma=\beta=0$.

\smallskip\noindent\emph{Compression for $n>0$.}
For general $u$, $\tau\ne0$. On $H=\ker d^*\cap u^\perp$ with
projection $\Pi=I-id^*/\tau$, \eqref{eq:cofactor} equals
$\tau\det(sI_H-\Pi D_b|_H)$, whose double root $\lambda$ satisfies
\begin{equation}\label{eq:trace}
 2\lambda=\tr(\Pi D_b|_H)=\tr D_b-d^*D_b i/\tau .
\end{equation}
By Lemma~\ref{lem:rigid}, $\lambda$ is linear in $u$ alone (its
$f$-part vanishes since the $c$-slope is zero), so
$d^*D_bi=\tau\,\ell(u)$ for a linear form $\ell$. Expanding by
\eqref{eq:Db} with $C(z)=\beta z+\gamma z^2$ gives
$\phi((g/u)(\ell(u)+C(z)\sigma+\gamma z\sigma_1))=\gamma\alpha\delta$.
Any bilinear form in $(w,u)$ constant on $(u^{-1},u)$ has the shape
$\phi(hwu)$ by Lemma~\ref{lem:row}, whence $h=gr$ and modulo $\Ann(g)$
(degree~$n$),
\begin{equation}\label{eq:red}
r u\equiv\ell(u)+(\beta z+\gamma z^2)\sigma+\gamma z\sigma_1 .
\end{equation}
When $n\ge2$ this forces $\beta=\gamma=0$ immediately: for $n=2$,
$\sigma,\sigma_1$ are independent on $\Ann(g)$, so choosing
$u\in\Ann(g)$ with $(\sigma,\sigma_1)=(0,1)$ and $(1,0)$ kills $\gamma$
then $\beta$; for $n=3$, evaluating \eqref{eq:red} at the generator
$e_\theta$ of $\Ann(g)$ (where $\sigma(e_\theta)\ne0$) compares the
$z^2$ and $z$ coefficients; for $n=4$, the right side has degree at
most two, forcing $r=0$ and hence $\gamma=\beta=0$.

\smallskip\noindent\emph{The remaining case $n=1$.}
Translate $M$ so $m=z^4-tz^3+hz^2+j_0z$ and $g\propto e=m/z$, whence
$L_e=ee^*$ and $\tau\propto u(0)^{-1}$. On the hyperplane $\sigma=0$,
the vector $x$ lies in the compressed plane and is an eigenvector of
$D_b$ with eigenvalue $\beta\sigma_1+\gamma\sigma_2$; substituting
$\tr D_b=(\beta-\gamma t)\sigma_1+2\gamma\sigma_2$ and
$d^*D_bi=\gamma\alpha\delta$ from \eqref{eq:Db} into \eqref{eq:trace}
yields $(\beta+\gamma t)\sigma_1+\gamma\alpha\delta/\tau=0$ on
$\sigma=0$. By independence of $\sigma,\sigma_1,u(0)$ we obtain
$\beta=-\gamma t$ and $\gamma\alpha\delta=0$.

Suppose $\gamma\ne0$. Subtracting an affine polynomial in $M$ makes
$L_b=\gamma L_e$, with $\tr D_b=2\kappa$ and $d^*D_bi=0$ for all $u$,
so \eqref{eq:trace} forces the unshifted repeated eigenvalue of
$\gamma L_e+ad^*$ to be zero. Because $P_aP_d=ke$ ($k\ne0$) has
degree three, after transposing by $*$ if needed (which conjugates
$T_x^*$ to $J_xA^*-J_{Ax}$ via $J_x$) we have $\deg P_a=1$, so
$P_{Ma}P_d=km$ and \eqref{eq:outer} applies to $Ma,d$. Using
$J_e=-u(0)F^{-1}$ and $[M,J_x]=ux^*-xu^*$ gives
$d^*J_e^{-1}J_xa=-k\phi(u/x)/u(0)$, and the operator \eqref{eq:Tx}
factors on $V$ as
\[
 J_e\big(\gamma(xe^*-x(0)I)+J_e^{-1}J_xa\,d^*\big).
\]
On the complement $\ker e^*$ to $\kk x$, the first summand is the
nonzero scalar $-\gamma x(0)$ and the second maps into $\ker e^*$
(since $e^*J_e^{-1}=u^*$) with nonconstant trace
$-k\phi(u/x)/u(0)$. Hence $T_x$ is generically invertible on $u^\perp$,
contradicting a zero eigenvalue.

Thus $\beta=\gamma=0$, establishing \eqref{eq:rankone}. Conversely, if
$A=a_0I+b_1M+ad^*$, then \eqref{eq:Db} makes $T_x|_{u^\perp}$ a scalar
plus a rank-at-most-one operator for every $x\in K=\spn{a,d}^\perp$,
which always has a repeated eigenvalue. This proves
Proposition~\ref{prop:cubic}.

\section{Kernel planes without cyclic vectors}\label{sec:noncyclic}

\begin{proposition}\label{prop:obs}
Assume the standing exclusions and generic cyclicity. If for general
$M$ and general $\omega\in\Sigma_M$ some projective member of the
binary pencil has skew rank two with kernel containing no cyclic
vector, then $\Rk(W)\le8$.
\end{proposition}

We prove this across Sections~\ref{sec:noncyclic}--\ref{sec:quadric},
varying $\phi$ while keeping cyclic coordinates fixed.

\subsection{Restriction to a nonunit hyperplane}
For a root $\theta$ of $m$ set $g=z-\theta$, $e_\theta=m/g\bmod m$,
$\rho_\theta(x)=x(\theta)$, and $H=gR=\ker\rho_\theta$ (orthogonal to
$\kk e_\theta$ under invertible $\omega_\phi$). A rank-two alternating
form $S$ has $\ker S\subset H$ iff $S|_{H\times H}=0$. Setting
$P_i(\phi)(x,y)=\phi(xA_iy-yA_ix)$ on $H$, the restriction test in a
basis of $\bigwedge^2 H^*$ is
\begin{equation}\label{eq:restrict}
P_1(\phi)\wedge P_2(\phi)\equiv0
       \quad\text{in }\bigwedge^2\!\left(\bigwedge^2 H^*\right).
\end{equation}
Since the nonunits are $\bigcup_\theta H_\theta$, irreducibility yields
a fixed $\theta$ satisfying \eqref{eq:restrict} generically (with skew
rank two tested on a kernel basis of $[P_1(\phi),P_2(\phi)]$).

By Lemma~\ref{lem:one}, $[P_1(\phi),P_2(\phi)]$ has either a fixed
kernel line---giving $P_A=0$, i.e., the family \eqref{eq:exception}
with $\lambda=\theta$ by Lemma~\ref{lem:zero}---or a fixed image line,
so $P_i=\ell_i S_H$ for independent linear forms $\ell_i$ on $R^*$ and
a nonzero alternating $S_H$ on $H$, with moving member
$\ell_2A_1-\ell_1A_2$.

In the moving case, identify $R'=\kk[z]/(m/g)$ with $H$ via
multiplication by $g$ and set $C_X(y)=X(gy)\bmod\kk e_\theta\in R'$
for $X\in W$. If $k\in R'$ spans the radical of $S_H$, then
$kC_i(y)=yC_i(k)$ for all $y\in R'$, so $D_i=C_i-L_{C_i(1)}$ kills $k$
and maps $R'$ into $\Ann(k)$. Since the alternating products
$xC_i(y)-yC_i(x)$ are the same scalar form times two independent
vectors in $\Ann(k)$, we get $\dim kR'=1$, so $k\propto(m/g)/(z-\nu)$
for a root $\nu$ of $m/g$. Thus $C_Xk=dk$ and $\rho_\nu C_X=d\rho_\nu$
on $R'$ with $d=C_X(1)(\nu)$. Lifting back to $R$ gives
\begin{equation}\label{eq:moving}
\begin{array}{ll}
 \nu=\theta:& W e_\theta\subseteq\ker(M-\theta I)^2,\\
 \nu\ne\theta:& W e_\nu\subseteq\langle e_\nu,e_\theta\rangle,\qquad
       \rho_\nu W\subseteq\langle\rho_\nu,\rho_\theta\rangle .
\end{array}
\end{equation}

\subsection{Multiplicity and variation}
Write $F(X)=\det X$ on $W$. By the linear change
$(M,z)\mapsto(M-zI,z)$ and Gauss's lemma, each irreducible homogeneous
factor $G$ of $F$ gives an irreducible separable polynomial $G(M-zI)$
over $\kk(W)$, so the eigenvalue multiplicities at general $M$ equal
the exponents in $F$. Since simple spectrum is excluded, either $F$ has
a repeated linear factor (all multiple eigenvalues are linear forms in
$M$) or $F=Q^2$ for an irreducible quadratic $Q$.

Working on an irreducible component of the ordered-root cover
dominating $W$, all rank and containment tests \eqref{eq:exception} and
\eqref{eq:moving} are constructible, so a finite choice of case and
labelled roots persists generically. Moreover, via $M=B+\lambda I$,
the incidence $G(M-\lambda I)=0$ is the product of $\{G(B)=0\}$ with
the $\lambda$-line, so generic assertions depending only on
$(M,\lambda)$ hold for general $B$ on $G=0$ (and likewise for
conjugate roots).

\begin{lemma}\label{lem:lines}
Let $L\subset W$ be the three-space defining a linear factor, and let
$B=M-\lambda I$ be general in $L$. It has rank three by cyclicity.
Suppose $\dim W\ker B\le2$ for general $B$, meaning that for a
generator $e(B)$ of the kernel, $\dim W e(B)\le2$. Then the lines
$\ker B$ span a \emph{fixed plane} $K\subset V$. The transpose version
holds for left kernels.
\end{lemma}
\begin{proof}
The annihilator $\{X\in W:Xe(B)=0\}$ has dimension at least two and
lies in $F=0$; since $B$ lies on no other component, it lies in $L$.
Hence the nonconstant rational kernel map on $\PP(L)$ (represented by a
primitive adjugate column, with finite base locus) is constant along a
line through a general point. Two lines for distinct values must meet
in the base locus, so all general points lie on lines through finitely
many base points on a fixed line. Thus a fixed representative $B_0$
kills $e(B)$ generically; as $\rk B_0\ge2$ and $e(B)$ varies, the
kernels span the fixed plane $K=\ker B_0$.
\end{proof}

\subsection{A fixed member of the restricted pencil}\label{sec:fixed}
At a multiple $\theta$ of length $n\ge2$ (with $N=J_n(0)$), the
$\theta$-cluster of $M+tA$ remains a single eigenvalue of multiplicity
$n$ over $\kk[[t]]$. In the characteristic polynomial at
$\theta+\delta$, the $t$-coefficient is therefore divisible by
$\delta^{n-1}$, whereas first-order expansion gives
$-\sum_{j=0}^{n-1}\delta^{n-1-j}\tr(N^jA_{\theta\theta})$ times a unit
modulo $\delta^n$. Hence $0=\tr(NA_{\theta\theta})=(n-1)c$ by
\eqref{eq:exception}, forcing $c=0$. Thus $A$ preserves both right and
left eigenlines at $\theta$ with a common eigenvalue $d$ (both lie in
the same unsplit cluster), so $B=M-\theta I$ and $C=A-dI$ are
independent with the same right and left null vectors. Calling the
projective plane of a repeated linear factor a \emph{repeated plane},
Lemma~\ref{lem:lines} applies immediately on it; for an irreducible
quadratic square we use the simultaneous pair $B,C$ in
Section~\ref{sec:quadric}.

At a simple $\theta$, pick a multiple root $\mu$ of length $n\ge2$,
with $p,r$ the cross-block column and row of $A$ between $\theta$ and
$\mu$ as in Lemma~\ref{lem:zero}. At $\mu+td+s^2y$ with $t=s^n$, the
same ramified Schur-complement expansion as in Lemma~\ref{lem:zero}
yields local leading determinant $y^n-(\mu-\theta)^{-1}r_1p_n$, which
would split the cluster unless $r_1p_n=0$. Hence $A$ preserves either
the right or the left eigenline at $\mu$, giving the dimension
hypothesis of Lemma~\ref{lem:lines} on a repeated plane (on one side or
the other).

\subsection{A moving member of the restricted pencil}
If $\nu$ in \eqref{eq:moving} belongs to a repeated plane,
Lemma~\ref{lem:lines} applies directly. For an irreducible quadratic
square both blocks have length two: if $\nu=\theta$, vanishing of
$d\det$ at $M-\theta I$ forces $\rho_\theta Xe_\theta=0$ for all
$X\in W$, turning \eqref{eq:moving} into a common eigenline; if
$\nu\ne\theta$, Galois conjugation swaps $\theta,\nu$ in
\eqref{eq:moving}, so $W$ preserves $\spn{e_\theta,e_\nu}$
(Section~\ref{sec:quadric}).

It remains to treat simple $\nu\ne\theta$ when there is a repeated
plane. If $\nu$ has degree two over $\kk(W)$ and $\theta$ is simple,
conjugating \eqref{eq:moving} again yields an invariant plane. If
$\theta$ is multiple, normalize $le_\nu=1$ and expand the simple
eigenpair of $M+tX$ with $le(t)=1$:
\[
\nu_1=lXe,\qquad
 (M-\nu I)e_1=-(X-\nu_1 I)e,\qquad
 \nu_2=lXe_1 .
\]
By \eqref{eq:moving}, $e_1\in\kk e_\theta$ and
$lX\in\spn{l,\rho_\theta}$, both killing $e_\theta$ when $\theta$ is
multiple; hence $\nu_2=0$ for all $X$. In characteristic zero,
vanishing of all second directional derivatives forces $\nu$ to be a
linear form on $W$.

For linear $\nu$, Lemma~\ref{lem:lines} gives a fixed plane
$K=\spn{e_\nu}$. Since $e(t)\in K$ generically, $e_1\in K$ is a nonzero
multiple of $e_\theta$ for some $X$ (else $We_\nu$ is a line), so
$K=\spn{e_\nu,e_\theta}$ and \eqref{eq:moving} forces $WK\subset K$.
In any invariant-plane case with a repeated linear factor, at least one
$2\times2$ diagonal block has determinant splitting into linear
eigenvalue forms on $W$; subtracting one eigenvalue form leaves a
singular $2\times2$ space with a common image or kernel line, producing
a common right or left eigenline of $W$ and a rank-one slice.

We are left with two geometric constructions: a repeated plane whose
general right (or left) null lines span a fixed plane
(Section~\ref{sec:plane}), and an irreducible quadratic square having
either an invariant plane or a family of lines with both null vectors
fixed (Section~\ref{sec:quadric}).

\section{Eight terms from a repeated plane}\label{sec:plane}
We have $W=\kk I\oplus L$ with $t^2\mid\det(tI+B)$ for every $B\in L$
and general $B$ of rank three. After transposing if necessary, the
general right null lines span a plane $K$. By polynomial continuation
every $B|_K$ has rank at most one with varying kernel, so their images
lie in a common line $\kk b$ ($b\notin K$, else $Wb\subset\kk b$) and
their coefficient rows span $K^*$.

Extend a basis $e_1,e_2$ of $K$ by $b,c$, set $U=\spn{b,c}$, and choose
coordinates $(p_1,p_2,z)$ on $L$ with $B|_K=bp^T$, writing
$p=(p_1,p_2)^T$ and $Jp=(-p_2,p_1)^T$:
\begin{equation}\label{eq:normal}
B(p,z)=
 \begin{pmatrix}
      0_{2\times2}& P\\
      p^T & h\\
      0 & r
 \end{pmatrix},
\end{equation}
where $P:U\to K$ and $h,r\in U^*$ are linear in $(p,z)$ (with
subscripts $p,z$ denoting the $p$-linear and $z$-coefficient parts).
Under the exclusions, $\rk B(0,1)=2$ and $r\not\equiv0$. For general
$(p,z)$, the right kernel is $\kk Jp\subset K$; vanishing of the
$t$-coefficient of $\det(tI+B)$ forces the left null vector to kill
both $Jp$ and $b\in\im B$, so it has coordinates $(\lambda p^T,0,\mu)$
with $\lambda\ne0$, giving
\begin{equation}\label{eq:wedge}
(p^T P)\wedge r=0 .
\end{equation}

\smallskip\noindent\emph{The four free entries.}
In coordinates $(k,w)\in K\oplus U$ with $w=(\xi,\eta)^T$, the four
rank-one terms $e_i\,t\,(k_i+\alpha_i(w))$ and $b\,p_i\,(k_i+\beta_i(w))$
($i=1,2$) absorb the entire restriction to $K$ while inserting an
arbitrary linear column $a(w)$ and linear row $g(w)$ into the residual
pencil on $U$ (columns ordered as $t,p_1,p_2,z$):
\begin{equation}\label{eq:residual}
\mathcal D(w)=
     \begin{pmatrix}
        a(w) & P_p(w) & P_z w\\
        \xi  & g(w)   & h_z w\\
        \eta & r_p(w) & r_z w
     \end{pmatrix},
\end{equation}
where $P_p(w)p=P(p,0)w$ and $r_p(w)p=r(p,0)w$. By \eqref{eq:pencil}, it
suffices to choose $a,g$ so that the binary quartic $\det\mathcal D$ is
square-free (in particular, a square-free leading coefficient in any
scalar parameter suffices by homogeneity of the discriminant).

\subsection{Two independent row directions}
Here the two entries of $r$ are coprime linear forms, so
\eqref{eq:wedge} gives $p^TP=\ell(p,z)r$ for a linear form $\ell$.

If $\ell_z\ne0$, comparing $z^2$ and $zp_i$ coefficients gives $r_z=0$
and $p^TP_z=\ell_z r(p,0)$, so both $P_z$ and $w\mapsto r_p(w)$ are
invertible. Scaling $(a,g)\mapsto(sa,sg)$, the $s^2$-coefficient of
$\det\mathcal D$ is
\[
\det[a(w),P_z w]\,\det\begin{pmatrix}g(w)\\r_p(w)\end{pmatrix},
\]
a product of two arbitrary binary quadratics; choosing disjoint simple
zeros yields a square-free quartic.

If $\ell_z=0$, write $\ell=p^Tl$ ($l\in K$). Replacing $c$ by $c+l$ in
\eqref{eq:normal} sends $P\mapsto P-lr=Jp\,d$ with $d\in U^*\setminus\{0\}$
(by the left-eigenvector exclusion) and leaves $r$ unchanged, while
$\smat{h_z\\r_z}$ is invertible since $\rk B(0,1)=2$. Putting
$\alpha=dw$, $\delta=r_zw$, and $\beta=h_zw$, eliminating the
$p$-columns in \eqref{eq:residual} yields
\begin{equation}\label{eq:quartic}
\det\mathcal D
   =\alpha\big[\alpha(\xi\delta-\eta\beta)
               -\delta\,g(w)J^{-1}a(w)
               +\beta\,r_p(w)J^{-1}a(w)\big].
\end{equation}
If $\alpha,\delta$ are independent, choose $a$ invertible and scale $g$
so that $g(w)J^{-1}a(w)$ has two simple zeros away from
$\alpha\delta=0$. If $\delta\propto\alpha$, then at the zero $w_0$ of
$\alpha$ we have $\beta(w_0)\ne0$ and $r_p(w_0)\ne0$; choosing $a$
invertible with $r_p(w_0)J^{-1}a(w_0)\ne0$ fixes a nonzero value of the
bracketed cubic at $w_0$, while varying $g$ adds $\alpha$ times an
arbitrary binary quadratic, allowing three distinct zeros away from
$w_0$.

\subsection{One row direction}
Write $r=\tau(p,z)r_0$. Since $r_0b\ne0$ (else the last row lies in
the last column), choose $c\in\ker r_0$ so $rw=\tau\xi$. Equation
\eqref{eq:wedge} gives $Pc=\kappa Jp$ with $\kappa\ne0$ (else
$\rk B\le2$), so $Pw=\kappa\eta Jp+\xi(Lp+zv)$. Scaling $a,g$ by $s$,
the $s^2$-coefficient of $\det\mathcal D$ is
$g_2(w)\det[a(w),C_1(w)]-g_1(w)\det[a(w),C_2(w)]$, where
\begin{equation}\label{eq:column}
C_i(w)=\tau_z\,\xi(\kappa\eta Je_i+\xi Le_i)-\tau_i\,\xi^2v
\qquad (i=1,2).
\end{equation}
If $\tau_z\ne0$, setting one entry of $g$ to zero makes
$\det[a(w),C_i(w)]$ equal to $\xi$ times an arbitrary quadratic or
fixed-times-arbitrary linear factors, giving four disjoint simple zeros
with the other entry of $g$.
If $\tau_z=0$, then $v\ne0$ and $h_zc\ne0$ by $\rk B(0,1)=2$. At
$\xi=0$, $\det\mathcal D\ne0$ for $\eta\ne0$ for all $a,g$; for
$\xi\ne0$, picking $\tau_i\ne0$ gives $C_i(w)=-\tau_i\xi^2v\ne0$, so
no projective zero is common to all $a,g$. Treating the eight entries
of $a,g$ as indeterminates, $\det\mathcal D$ has degree at most one in
each; by Gauss's lemma any repeated factor over the rational function
field would be independent of all eight, contradicting the absence of a
common zero. Characteristic zero gives geometric square-freeness and
completes \eqref{eq:residual}.

\section{The square of an irreducible quadratic}\label{sec:quadric}
Write $F=Q^2$ with $Q$ irreducible of rank three or four, $Q(I)=1$, and
denote by $\mathcal Q\subset\PP(W)$ the quadric $Q=0$. By
Lemma~\ref{lem:pencil} we may assume that every two rank-two points
span a line on $\mathcal Q$, so their linear span is totally isotropic
for $Q$.

\subsection{An invariant plane}
Suppose $W$ preserves a plane $K$, with diagonal blocks $P,Z$ and upper
right block $Y$. Both $\det P$ and $\det Z$ equal $Q$, so $P(X)$ and
$Z(X)$ share the same characteristic polynomial for every $X\in W$.
If $\rk Q=3$, neither $P$ nor $Z$ can be an isomorphism to $M_2$, so
both kernels equal the radical of $Q$; its generator lies in the upper
right block with rank two and kernel and image $K$, giving eight terms
by Lemma~\ref{lem:block}.
If $\rk Q=4$, both $P$ and $Z$ are isomorphisms. On any ruling line of
$\mathcal Q$, both blocks have rank one, and choosing primitive null
vectors $l$ (left for $P$) and $v$ (right for $Z$) of degree at most
one gives rank two whenever $lYv=0$, which always has a zero. Thus
every line of a ruling carries a rank-two point; yet a totally
isotropic subspace for a nondegenerate quaternary form has dimension at
most two and cannot meet every line of a disjoint ruling,
contradiction.

\subsection{Lines with both null vectors fixed}
In the remaining case of Section~\ref{sec:fixed}, a general
$[B]\in\mathcal Q$ lies on a line of matrices sharing both its right
and left null vectors; deleting the shared zero row and column yields
a $3\times3$ pencil whose cubic determinant gives a rank-two point on
every such line.

If $\rk Q=3$, $\mathcal Q$ is a cone and every line passes through its
vertex $[B_0]$. Thus $B_0$ kills all general right null lines, which
therefore span $K=\ker B_0$ (a plane, as $\rk B_0\ge2$ and the kernels
vary). Every $2\times2$ minor of $X|_K$ vanishes on $\mathcal Q$, hence
is a scalar multiple of $Q$; evaluating at $I$ gives
$\bigwedge^2(X|_K)=Q(X)\bigwedge^2(I|_K)$, so $WK\subset K$ and the
invariant-plane case applies.

If $\rk Q=4$, infinitely many of these simultaneous-null-vector lines
belong to one pairwise-disjoint ruling of $\mathcal Q\cong\PP^1\times\PP^1$.
Their distinct rank-two points span a totally isotropic space, hence
fill an entire opposite ruling line $\PP(H)$ of rank-two matrices.
Let $e_B,l_B$ be the right and left null vectors of a general
$[B]\in\mathcal Q$. We claim
\begin{equation}\label{eq:nonzero}
H e_B\ne0,\qquad l_B H\ne0 .
\end{equation}
Otherwise (say $He_B=0$) the general null lines span a plane $K$ killed
by $H$, so $X\mapsto X|_K$ factors through $W/H$ and has rank at most
one on $\mathcal Q$. Because $H^\perp=H$, for every $X\notin H$ one can
solve $Q(X+C)=0$ linearly for $C\in H$, so the affine cone of
$\mathcal Q$ projects densely onto $W/H$, forcing $\rk(I|_K)\le1$,
contradiction (and similarly by transposition).

Pick two general points $[B_1],[B_2]\in\mathcal Q$ satisfying
\eqref{eq:nonzero} whose span complements $H$ and has nonzero mutual
polar pairing (nonempty open conditions on $\mathcal Q^2$). Choose
$C\in H$ with $Ce_{B_i}\ne0$ and $l_{B_i}C\ne0$ ($i=1,2$), complete to
a basis $C,C'$ of $H$, and factor $C=UV$ with inner dimension two.
Choosing $a,b\in\kk^2$ with $ba\ne0$ so that $D=U(ab/ba)V$ satisfies
$l_{B_i}De_{B_i}\ne0$ for both $i$, both $D$ and $C-D$ have rank one.
Together with two rank-one summands for $C'$, these four terms absorb
$H$ and allow adding $\epsilon(s+t)D$ to $sB_1+tB_2$, giving
determinant
\[
c_0s^2t^2+\epsilon(s+t)\tr(\adj(sB_1+tB_2)D),\qquad c_0\ne0 .
\]
The $\epsilon$-coefficient is nonzero at both $[1:0]$ and $[0:1]$, so
the two quartics are coprime; as in Lemma~\ref{lem:C2}, general
$\epsilon$ yields four simple zeros and \eqref{eq:pencil} supplies the
final four terms. Together with Section~\ref{sec:plane}, this proves
Proposition~\ref{prop:obs}.

\subsection{Simultaneous choices and conclusion}\label{sec:assembly}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Proposition~\ref{prop:witness} gives the lower bound. By
Propositions~\ref{prop:seven}, \ref{prop:sing} and~\ref{prop:der}
and Lemma~\ref{lem:pencil}, we may assume the standing exclusions
and choose a general cyclic $M$. Unless eight terms already suffice,
Proposition~\ref{prop:pf} gives a simple root or a double root passing
the coefficient test for general nonsingular $\omega\in\Sigma_M$.

The obstruction in Proposition~\ref{prop:obs} is constructible: on the
ordered-root cover, clear pivots in the two-column minors of
\eqref{eq:restrict} and the skew test on a kernel basis, then take the
union over eigenvalues. If dense, Proposition~\ref{prop:obs} gives
eight terms; otherwise every rank-two root for general $M,\omega$ has a
cyclic kernel vector.

Fix such a root $A$ and a transverse $D$. On $V\times\PP(K)$,
Lemma~\ref{lem:C2} yields a nonempty open set satisfying~(C2).
Normalizing $u^*x=1$ there, the cubic discriminant is regular by
\eqref{eq:krylov} and generically nonzero by Proposition~\ref{prop:cubic}
(since \eqref{eq:rankone} would give a rank-one slice). At a double
root with fixed basis $x_1,x_2$ of $K$, the basis-invariant test
\[
  \pair{J_{x_1}Ax_2-J_{x_2}Ax_1}{Y_x}\ne0
\]
is equivalent to \eqref{eq:b} and holds on a nonempty open set by
Proposition~\ref{prop:pf}. By irreducibility these nonempty open sets
intersect, and Proposition~\ref{prop:abs} yields eight terms.
\end{proof}

\section{Real rank of complex \texorpdfstring{$2\times2$}{2 x 2} slice spaces}\label{sec:real}

Over the real field, the exterior-algebra witness of
Proposition~\ref{prop:witness} still forces $\MaxR_{\mathbb R}(4,4,4)\ge8$.
Let $\operatorname{realify}_2\colon M_2(\mathbb C)\hookrightarrow M_4(\mathbb R)$
denote the standard realification embedding, replacing each complex entry
$a+bi$ by the $2\times2$ real block $\smat{a&-b\\b&a}$. In this section we
establish two unconditional real upper bounds, both formally verified in
Lean~4 alongside the complex theorem above.

\begin{theorem}[Universal real rank of complex $2\times2$ slice spaces]\label{thm:m2c-real}
For every four-slice family $T_1,\dots,T_4\in M_2(\mathbb C)$, the realified
tensor $(\operatorname{realify}_2(T_k))_{k=1}^4$ in $M_4(\mathbb R)$ has
real tensor rank at most eight.
\end{theorem}

One of its main ingredients is a standalone real-rank theorem valid for
arbitrary real four-spaces in $M_4(\mathbb R)$:

\begin{theorem}[Complete real invariant-plane theorem]\label{thm:real-invplane}
Let $U_1,\dots,U_4\in M_4(\mathbb R)$ be a four-slice family whose real span
contains an invertible matrix and which preserves a real two-plane (more
generally, maps a fixed real two-plane $P$ into a fixed real two-plane $Q$).
Then the real tensor rank of $(U_1,\dots,U_4)$ is at most eight.
\end{theorem}

The proof of Theorem~\ref{thm:m2c-real} assembles four components:
\begin{enumerate}
\item[(i)] \emph{Hat duality and singular reduction.}
Identify $\mathbb R^4$ with Hamilton's quaternions $\mathbb H$ in the
ordered basis $(e_0,e_1,e_2,e_3)=(1,i,j,k)$, and let $L_p,R_q\in M_4(\mathbb R)$
denote left and right quaternion multiplication. The sixteen products
$L_{e_h}R_{e_k}$ form an orthogonal basis of $M_4(\mathbb R)$ with Frobenius
Gram matrix $4I_{16}$. The resulting coordinate map $X\mapsto\widehat X$
(an orthogonal linear isomorphism of $M_4(\mathbb R)$ after scaling by $2$)
satisfies
\[
 \widehat{uv^T}=\tfrac14 J(L_{Jv}R_u)^T,
 \qquad J=\diag(1,-1,-1,-1),
\]
and therefore sends the cone of nonzero real rank-one matrices bijectively
onto $\mathbb R_{>0}\cdot O^-(4)$, the cone of positively scaled
negative-determinant orthogonal matrices (using $-I_4\in\mathrm{SO}(4)$).
Thus a real slice space $W\subset M_4(\mathbb R)$ has real rank at most eight
if and only if $\widehat W$ lies in the span of eight elements of $O^-(4)$
(Figure~\ref{fig:hat-duality}).

\begin{figure}[t]
\centering
\begin{tikzcd}[column sep=3.4em, row sep=2.5em]
  W \subset M_2(\mathbb C)
    \arrow[r, hook, "\operatorname{realify}_2"]
  & M_4(\mathbb R) \cong \mathbb H \otimes_{\mathbb R} \mathbb H
    \arrow[r, "\widehat{(\cdot)}", "\sim"']
  & M_4(\mathbb R) \\
  & \{uv^T \neq 0\}
    \arrow[u, hook, "\text{real rank-$1$ cone}"']
    \arrow[r, "\sim"]
  & \mathbb R_{>0}\cdot O^-(4)
    \arrow[u, hook]
\end{tikzcd}
\caption{Hat duality for realified $2\times2$ complex slice spaces (Section~\ref{sec:real}). Under the orthogonal isomorphism $X \mapsto \widehat X$ in the quaternion basis $\{L_{e_h}R_{e_k}\}$, nonzero real rank-one matrices correspond bijectively to positively scaled negative-determinant orthogonal matrices $\mathbb R_{>0}\cdot O^-(4)$, reducing Theorem~\ref{thm:m2c-real} to spanning $\widehat W$ by eight elements of $O^-(4)$ (via two orthogonal frames $\{DR\}+\{D'T\}$ in the division stratum and four doublet pairs in the singular $d=1$ stratum).}
\label{fig:hat-duality}
\end{figure}
Every four-space $W\subset M_2(\mathbb C)$ containing a nonzero singular
matrix either splits via two singular slices with invertible sum (giving a
real diagonalizable $4+4$ decomposition), lies in the $d=2$ invariant-plane
stratum, or reduces to the singular $d=1$ normal form $W_{\mathrm{nf}}(f_1,f_2)$
(including the residual space $W_0$ at $f_1=0$). Hat duality and complex
outer-product doublets supply three explicit eight-term certificates
covering all parameter regimes of $W_{\mathrm{nf}}(f_1,f_2)$ and $W_0$.

\item[(ii)] \emph{Finsler--Calabi definite reduction and division spaces.}
If $W\subset M_2(\mathbb C)$ is a division four-space (no nonzero real
combination has zero complex determinant), the real and imaginary parts of
$\det|_W$ form two real symmetric $4\times4$ quadratic forms with no common
nontrivial zero. By the Finsler--Calabi theorem, a real linear combination of
the two forms is positive definite; simultaneous diagonalization transforms
$\det|_W$ into $\sum_{j=0}^3 c_j x_j^2$ with $c_j\in\mathbb C^\times$.
Combined with the classification of complex linear determinant-preserving
maps on $M_2(\mathbb C)$ ($X\mapsto AXB$ or $X\mapsto AX^TB$ with
$\det(AB)=1$), every division four-space is equivalent to the four-phase
normal form
\[
 \operatorname{span}_{\mathbb R}\{L_{e_j}R_{q_j}:0\le j\le 3\}
\]
with nonzero complex right phases $q_j\in\mathbb C^\times\subset\mathbb H$.
Any four nonzero complex phases are covered columnwise by two real orthogonal
$4\times4$ quaternion frames, yielding an explicit eight-term real
decomposition.

\item[(iii)] \emph{Real $4\times4$ pencil rank-$5$ theorem and perturbation escape.}
Every real $4\times4$ matrix pencil $(A,B)$, whether regular or singular,
has real tensor rank at most five unless it is regular and equivalent to
$(I,C)$ whose traceless shift $C_0=C-\mu I$ satisfies $C_0^2=\lambda I$ with
$\lambda\le0$ and $\rk C_0\ge2$. Moreover, if such an exceptional matrix $C$
remains exceptional under every real rank-one perturbation $C+\tau uv^T$
($u,v\ne0$), then necessarily $C_0^2=0$ and $C_0u=0$.

\item[(iv)] \emph{Complete real invariant-plane theorem.}
Normalizing an invertible slice to $I$ puts $W$ in block upper-triangular
form $\smat{P&Y\\0&Z}$ with $P(I)=Z(I)=I_2$. Exhausting all real linear
regimes of the $2\times2$ block maps $(P,Z)$---combining an explicit
transpose-block certificate, equal and proportional full-block reductions,
nonproportional invertible block pairs, and rank-deficient reductions driven
by the real pencil rank-$5$ theorem and perturbation escape---proves
Theorem~\ref{thm:real-invplane}. Applied to the $d=2$ singular stratum in
$M_2(\mathbb C)$, this completes the proof of Theorem~\ref{thm:m2c-real}.
\end{enumerate}

\section{Open questions}
What is the maximal rank of a real $4\times4\times4$ tensor?
The exterior-algebra example gives $\MaxR_{\mathbb R}(4,4,4)\ge8$, and
Theorems~\ref{thm:m2c-real} and~\ref{thm:real-invplane} establish the upper
bound of eight for all realified $M_2(\mathbb C)$ four-spaces and all real
invariant-plane spaces. The complex upper-bound argument of
Section~\ref{sec:absorb}, however, requires more than the existence of
complex solutions: both the perturbation $F=M-uu^*$ and the residual
$3\times3$ pencil must attain simple real spectra. Two obstructions remain
open for full $\MaxR_{\mathbb R}(4,4,4)=8$:
\begin{enumerate}
\item[(a)] non-$M_2(\mathbb C)$ real four-spaces whose binary Pfaffian
$q_\omega$ has nonpositive discriminant for every nonsingular
$\omega\in\Sigma_M$; and
\item[(b)] an unconditional real version of condition~(C3) (simple real
spectrum of the quotient cubic) on non-$M_2(\mathbb C)$ real division spaces.
\end{enumerate}

\end{document}